\documentclass[aps,prl,reprint,superscriptaddress,nofootinbib]{revtex4-2}
\usepackage{amsmath,amssymb,amsthm,bm}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\1}{I}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\begin{document}
\title{Bayesian Weak Commutativity Does Not Guarantee Attainability of the Nagaoka--Hayashi Bound}
\author{Qihang Wang}
\email{2501110049@stu.pku.edu.cn}
\affiliation{School of Mathematical Sciences, Peking University, Beijing 100871, China}
\hypersetup{
 pdftitle={Bayesian Weak Commutativity Does Not Guarantee Attainability of the Nagaoka-Hayashi Bound},
 pdfauthor={Qihang Wang},
 pdfsubject={Bayesian quantum estimation and measurement incompatibility},
 pdfkeywords={Bayesian estimation, Nagaoka--Hayashi bound, normalization witness, precision gap, POVM}
}

\begin{abstract}
Bayesian weak commutativity has been suggested as the most likely condition for reaching the Nagaoka--Hayashi (NH) bound in multiparameter estimation. We show that it is not sufficient. For a full-rank four-level ensemble obeying it exactly, the effects required for NH equality cannot sum to the identity. We find the optimal risk exactly: it lies strictly above the bound and needs seven outcomes, while projective readout on the four levels adds over seven times the NH gap. A robust normalization witness bounds the gap from below across a family including truncated oscillator ladders.
\end{abstract}
\maketitle

\textit{Introduction}---When a quantum probe must reveal several
parameters at once, such as the components of a vector field
\cite{Kaubruegger2023}, the optimal measurements for the individual
parameters are generally incompatible
\cite{Helstrom1976,Holevo2011,Ragy2016,DemkowiczDobrzanski2020}.
With collective measurements on many copies, the quantum
Cram\'er--Rao bound is asymptotically attainable exactly when the
symmetric logarithmic derivatives commute on average in the probe
state, the weak-commutativity condition \cite{Ragy2016}. For
single-copy, locally unbiased estimation, the Nagaoka--Hayashi (NH)
bound extends Nagaoka's two-parameter bound
\cite{Nagaoka1989,Nagaoka1991} to more parameters
\cite{Hayashi1999,Conlon2021}; it is a semidefinite program
\cite{Conlon2021} with a Bayesian counterpart \cite{Suzuki2024}.
In the local setting, a vanishing averaged commutator does not
guarantee that NH is reached: a rank-three four-level example misses the bound
\cite{Conlon2025}.

Bayesian estimation asks a different question: the parameters follow
a known prior, estimates may be biased, and one minimizes the
prior-averaged squared error
\cite{Personick1971,Rubio2020,Suzuki2024,Albarelli2026}.
Albarelli, Branford, and Rubio \cite{Albarelli2026} showed that the
Bayesian NH bound relaxes one requirement, namely that the first and
second moments of the estimates come from a single normalized
measurement. They proved that the bound is reached for two-parameter
qubit models and suggested Bayesian weak commutativity as the most
likely general condition for this; all their examples satisfy it and
appear to reach the bound. Neither the local counterexample nor recent related
results settle this: a different Bayesian bound attainable for qubits
\cite{Zhao2026}, numerical NH saturation for a qubit channel
\cite{Bia2026}, and bounds on the number of outcomes an optimal
measurement needs \cite{Yamagata2026}.

In this Letter, we show that the condition is not sufficient. A receiver
is given one copy of a four-level system, prepared in one of four known
full-rank states, and estimates two real coordinates; we minimize the
prior-averaged squared error over all positive operator-valued
measures (POVMs) and estimators. Weak commutativity holds exactly, but
every effect required for NH equality has the same fixed ratio between
two level populations, and the identity does not, so these effects
can never form a complete measurement. A normalization witness, an
observable that is nonpositive on all such effects but has positive
trace, captures this mismatch, and its robust form makes the risk gap
quantitative. We find the exact optimal risk and a seven-outcome
measurement attaining it, and prove that fewer outcomes cannot.
Projective measurements (PVMs) on the same four levels have a strictly
larger exact minimum, attained with four outcomes.

The obstruction is not tied to one ladder: across a family that
contains truncated oscillator and pair-annihilation ladders, a robust
witness shows that at least \(1/3420\) of the risk reduction predicted
by NH is unattainable, and on the oscillator slice we find the optimal
measurement exactly.

\textit{The estimation task}---A prior \(\pi\) selects a dimensionless
label \(\theta\in\mathbb R^2\) and a state \(\rho_\theta\) on \(\C^4\).
For unweighted squared error, only three prior moments matter: the
average state
\(S=\mathbb E_\pi\rho_\theta\), the label--state correlations
\(B_j=\mathbb E_\pi(\theta_j\rho_\theta)\), and
\(\lambda=\mathbb E_\pi\|\theta\|^2\), which is the risk of always
reporting zero. A measurement is a normalized, countably additive POVM
\(P\) on an arbitrary outcome space \(\mathcal O\), followed by a
measurable report \(a:\mathcal O\to\mathbb R^2\). Its risk is
\begin{equation}
 \mathcal L(P,a)=\mathbb E_\pi\int_{\mathcal O}
 \|a(\omega)-\theta\|^2\Tr[\rho_\theta P(\dd\omega)].
 \label{eq:risk}
\end{equation}
We write \(\mathcal L_{\min}\) for the infimum over all measurements
and reports. The symmetric posterior-mean operators \(S_j\) are defined
by \(SS_j+S_jS=2B_j\) \cite{Personick1971}, and Bayesian weak
commutativity is the condition
\begin{equation}
 \Tr(S[S_1,S_2])=0.
 \label{eq:weak}
\end{equation}
It constrains only this average; the two operators themselves need not
commute. For Hermitian \(V_1,V_2\), the two-parameter NH bound reads
\begin{equation}
\begin{split}
 \mathcal L_{\mathrm{NH}}=\lambda+\inf_{V_1,V_2}\bigl\{
 &\Tr S(V_1^2+V_2^2)-2\sum_j\Tr B_jV_j\\
 &+\|iS^{1/2}[V_1,V_2]S^{1/2}\|_1\bigr\}.
\end{split}
 \label{eq:nh}
\end{equation}
The last term is a trace norm, and, unlike in the local bound, the
pair \(V_1,V_2\) is not constrained by unbiasedness.
Equations~\eqref{eq:nh} and \eqref{eq:weak} are Eqs.~(45) and (75) of
Ref.~\cite{Albarelli2026}, whose Sec.~6 suggests the latter as the
most likely attainability condition.

\textit{A four-level counterexample}---Let
\(C=|1\rangle\langle2|+2|2\rangle\langle3|+3|3\rangle\langle4|\) be a
weighted ladder operator, and let \(X=(C+C^\dagger)/2\) and
\(Y=(C-C^\dagger)/(2i)\) be its two finite-level quadratures. At the
maximally mixed average \(S=I/4\) the trace in Eq.~\eqref{eq:weak}
vanishes for every ensemble, so we make the populations unequal. With
the population ratio \(k=S_{33}/S_{11}=1000001/1000000\), define
\begin{equation}
\begin{split}
 p&=\left[2+2k-\frac{4(k-1)}{9(1+k)^2}\right]^{-1},\\
 q&=kp,\quad t=q-\frac{4p(k-1)}{9(1+k)^2},\\
 S_k&=\operatorname{diag}(p,p,q,t).
\end{split}
 \label{eq:nonscalar}
\end{equation}
Unless stated otherwise, \(k\) is fixed at this rational value. Set \(U=\operatorname{diag}(-1,-1,-1,1)\),
\(K_{\pm,k}=S_k(I\pm U)/2\), and
\(B_k=CK_{+,k}+K_{-,k}C\).
The nonzero entries of \(B_k\), just above the diagonal, are
\(\beta_1=p\), \(\beta_2=2p\), and \(\beta_3=3(q+t)\); we write
\(B_k=B_{1,k}+iB_{2,k}\) with Hermitian \(B_{j,k}\).
The four equiprobable preparations are
\begin{equation}
 \theta_{s,j}=10s e_j,\qquad
 \rho_{s,j}=S_k+sB_{j,k}/5,\quad s=\pm1,\ j=1,2 .
 \label{eq:principalprior}
\end{equation}
They have average state \(S_k\), first moments \(B_{j,k}\), and
\(\lambda=100\). Diagonal dominance gives
\(\rho_{s,j}\succeq I_4/20\), so every preparation has full rank.
The posterior-mean operators have upper entries \(h_j\) and \(-ih_j\),
with \(h_1=1/2\), \(h_2=2p/(p+q)\), and \(h_3=3\). Thus
\begin{equation}
 \Tr(S_k[S_{1,k},S_{2,k}])
 =2i[(p-q)h_2^2+9(q-t)]=0 .
 \label{eq:nonscalarwc}
\end{equation}
The choice of \(t\) makes the two terms cancel; since the populations
are unequal, this is a genuine constraint rather than an identity.
We use the phase symmetry of the moments only to construct
measurements, never to restrict competing ones.

This single task has three distinct precision levels:
\begin{equation}
 \mathcal L_{\mathrm{NH},k}
 <\mathcal L_{\min,k}
 <\mathcal L_{\mathrm{PVM},k}.
 \label{eq:riskhierarchy}
\end{equation}
Here \(\mathcal L_{\mathrm{PVM},k}\) is the infimum over projective
measurements on the original \(\C^4\) with arbitrary reporting rules.
The optimum over general measurements and its distance from NH are
\begin{equation}
 \mathcal L_{\min,k}=\lambda-\sum_i c_{i,k},\qquad
 \Gamma_k=\Tr T_{0,k}-\sum_i c_{i,k}>1/32 ,
 \label{eq:nonscalargap}
\end{equation}
where \(T_{0,k}=\operatorname{diag}(0,p,4p+9t,9q)\) and the algebraic
numbers \(c_{i,k}\) are defined by the construction below and in
Appendix~\ref{app:nonscalaroptimal}. Their certified enclosures give
\(\mathcal L_{\min,k}\approx94.2859248008006880\) and
\(\Gamma_k\approx0.0359263355222758\), and the exact projective
minimum of Eq.~\eqref{eq:mainpvmexact} is
\(\mathcal L_{\mathrm{PVM},k}\approx94.5557442485432417\).
The gap \(\Gamma_k\) is thus about \(0.6\%\) of the risk reduction
predicted by NH,
\(\lambda-\mathcal L_{\mathrm{NH},k}=\Tr T_{0,k}\approx5.75\), whereas
the extra cost of projective readout,
\(\mathcal L_{\mathrm{PVM},k}-\mathcal L_{\min,k}\approx0.270\), is more
than seven times larger [Fig.~\ref{fig:hierarchy}(b)].
Table~\ref{tab:precisionclasses} in Appendix~\ref{app:seven}
summarizes the three benchmarks.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,>=stealth,line cap=round]
 \definecolor{povmblue}{HTML}{0072B2}
 \definecolor{pvmorange}{HTML}{D55E00}
 \path[use as bounding box] (-.15,-.5) rectangle (8.45,3.85);
 \node[anchor=west] at (-.1,3.62) {\textbf{(a)} NH-equality effects};
 \begin{scope}[shift={(.42,.16)},x=1.2cm,y=1.2cm]
  \fill[gray!15] (0,0) -- (1.8,.8) -- (1.8,2.05) -- (0,2.05) -- cycle;
  \draw[->,gray] (0,0) -- (1.95,0) node[below,black] {\(E_{33}\)};
  \draw[->,gray] (0,0) -- (0,2.2) node[left,black] {\(E_{22}\)};
  \draw[gray!70,densely dotted] (1,.444) -- (1,1) -- (0,1);
  \draw[gray] (1,0) -- (1,.05);
  \node[below] at (1,0) {\(1\)};
  \node[left] at (0,1) {\(1\)};
  \draw[povmblue,line width=1.3pt] (0,0) -- (1.8,.8)
   node[pos=.6,below,sloped,inner sep=2pt] {\(9E_{22}=4E_{33}\)};
  \draw[->,line width=.8pt] (.45,.2) -- ++(-.223,.502)
   node[anchor=south west,inner sep=1pt] {\(W\)};
  \draw[gray] (.45,.2) ++(.0985,.0438) -- ++(-.0438,.0985) -- ++(-.0985,-.0438);
  \draw[fill=white] (.92,1) -- (1,1.08) -- (1.08,1) -- (1,.92) -- cycle;
  \node[anchor=west] at (1.08,1.02) {\(I_4\)};
  \node[anchor=west] at (.06,1.72) {\(\mathrm{Tr}\,WE>0\)};
 \end{scope}
 \node[anchor=west] at (3.95,3.62) {\textbf{(b)} Bayes risk \(\mathcal L\)};
 \begin{scope}[shift={(4.98,.14)}]
  \def\ys#1{(#1-94.22)*8.4}
  \draw[->,gray] (0,0) -- (0,3.0);
  \fill[white] (-.07,.07) rectangle (.07,.15);
  \draw[gray] (-.08,.04) -- (.08,.1) (-.08,.12) -- (.08,.18);
  \foreach \v/\l in {94.25/94.25,94.40/94.40,94.55/94.55}
   \draw[gray] (-.04,{\ys{\v}}) -- (.04,{\ys{\v}})
    node[left=2pt,black] {\(\l\)};
  \draw[gray!85,densely dashed,line width=.9pt]
   (.08,{\ys{94.2499985}}) -- (2.95,{\ys{94.2499985}});
  \node[anchor=north west,inner sep=1pt] at (.18,{\ys{94.2499985}-.04})
   {NH bound};
  \draw[povmblue,line width=1.3pt]
   (.08,{\ys{94.2859248}}) -- (2.95,{\ys{94.2859248}});
  \node[anchor=south west,povmblue,inner sep=1pt]
   at (.08,{\ys{94.2859248}+.05}) {POVM: 7 outcomes};
  \draw[pvmorange,line width=1.3pt]
   (.08,{\ys{94.5557442}}) -- (2.95,{\ys{94.5557442}});
  \node[anchor=north west,pvmorange,inner sep=1pt]
   at (.08,{\ys{94.5557442}-.06}) {PVM: 4 outcomes};
  \draw[<->,line width=.6pt] (3.15,{\ys{94.2859248}+.03})
   -- (3.15,{\ys{94.5557442}-.03})
   node[midway,left,inner sep=2pt] {\(\approx0.270\)};
  \draw[<->,line width=.6pt] (3.15,{\ys{94.2499985}+.02})
   -- (3.15,{\ys{94.2859248}-.02});
  \node[anchor=north east,inner sep=1pt] at (3.3,{\ys{94.2499985}-.04})
   {\(\Gamma_k\approx0.036\)};
 \end{scope}
\end{tikzpicture}
\caption{Why weak commutativity is not enough, for the ensemble of
Eq.~\eqref{eq:principalprior}. (a) Two diagonal entries of an effect
\(E\). Every effect allowed by NH equality, and every sum of them, lies
on the ray \(9E_{22}=4E_{33}\), where \(\Tr WE=0\) for the witness
\(W=\operatorname{diag}(0,9,-4,0)\) (arrow, normal to the ray).
The identity lies in the shaded region \(\Tr WE>0\) (\(\Tr W=5\)) and
cannot be reached.
(b) NH bound (dashed) and exact optima over all POVMs and over PVMs
on \(\C^4\), rounded, on a truncated axis (no error bars); arrows mark
\(\Gamma_k\) and the projective excess. Generative AI assisted
the figure design and TikZ source.}
\label{fig:hierarchy}
\end{figure}

\textit{Why the NH bound cannot be reached}---For a Hermitian
contraction \(R\), put
\(K_\pm(R)=S_k^{1/2}(I\pm R)S_k^{1/2}/2\) and
\(q_R(Z)=\Tr[ZK_+(R)Z^\dagger+Z^\dagger K_-(R)Z]\).
The quadratic and trace-norm terms of Eq.~\eqref{eq:nh} together equal
\(\sup_R q_R(Z)\), with \(Z=V_1+iV_2\).
At \(Z=C\) the supremum is attained at \(R=U\), for which
\(K_\pm(U)=K_{\pm,k}\). Keep \(R=U\) fixed and perturb
\(Z=C+\Delta\). By the definition of \(B_k\), the terms linear in
\(\Delta\) cancel, leaving the nonnegative \(q_U(\Delta)\). Taking the
supremum over \(R\) can only raise the objective, and leaves it
unchanged at \(C\). Hence \(Z=C\) is a global NH minimizer, the optimal
NH operators are the quadratures, \(V_1=X\) and \(V_2=Y\), and
\(\mathcal L_{\mathrm{NH},k}=\lambda-\Tr T_{0,k}\).

To compare with actual measurements, group the outcomes by their
complex report \(z=a_1+ia_2\); this defines a POVM \(M\) on the complex
plane. With
\[
 F_k(z)=|z|^2S_k-\bar zB_k-zB_k^\dagger+T_{0,k},
\]
expanding the risk gives
\begin{equation}
 \mathcal L-\mathcal L_{\mathrm{NH},k}
       =\int_{\C}\Tr[F_k(z)M(\dd z)] .
 \label{eq:principaldual}
\end{equation}
This is the standard Bayesian operator-duality comparison
\cite{Holevo1973,Albarelli2026}; local conic bounds \cite{Hayashi2023}
use a different objective. Because \(S_k\) has full rank,
Eq.~\eqref{eq:principaldual} holds for every finite-risk measurement,
including continuous or singular ones with unbounded reports, and it
does not require the first moments of \(M\) to match the NH optimizer.

Since
\(F_k(z)=(z-C)K_{+,k}(\bar z-C^\dagger)+(\bar z-C^\dagger)K_{-,k}(z-C)\succeq0\),
every report adds nonnegative excess risk, and reaching NH requires
all of it to vanish: the density of \(M\) with respect to the scalar
measure \(\mu=\Tr M\) must have its range in the kernel of \(F_k(z)\)
for \(\mu\)-almost every report \(z\)
(Appendix~\ref{app:globalcomparison}). A kernel vector satisfies
\(z\psi_1=\psi_2\), \(z\psi_2=2\psi_3\), \(z\psi_3=3\psi_4\), and
\(\bar z\psi_4=3\psi_3\): the first three components of \(C\psi=z\psi\)
and the last component of \(C^\dagger\psi=\bar z\psi\) hold.
Nonzero solutions exist only at \(z=0\) and on the circle \(|z|=3\), and
all obey \(9|\psi_2|^2=4|\psi_3|^2\). Every effect built from them
inherits this balance, whereas the identity has equal populations on
both levels; summing such effects to the identity would require
\(9=4\), however many outcomes are used. No POVM, finite or
continuous, attains NH.

\textit{Normalization witnesses}---This population mismatch can be
detected by a single observable, much as an entanglement witness
detects entanglement \cite{Terhal2000}. Consider any comparison identity of
the form~\eqref{eq:principaldual}, valid for every finite-risk
measurement, with \(F(z)\succeq0\). We call a Hermitian \(W\) a
normalization witness if \(\Tr W>0\) while \(\psi^\dagger W\psi\le0\)
for every kernel vector \(\psi\) of every \(F(z)\). If a POVM attained
NH, its density \(M_z\) would lie in these kernels, giving the
contradiction \(\Tr W=\int\Tr(WM_z)\,\mu(\dd z)\le0\). In our example
\(W=\operatorname{diag}(0,9,-4,0)\) measures the population imbalance:
\(\psi^\dagger W\psi=0\) on every kernel vector, whereas \(\Tr W=5\)
[Fig.~\ref{fig:hierarchy}(a)].

Conversely, if no witness exists, NH is attained. Suppose \(F\) is
continuous and \(F(z)\succ0\) for large \(|z|\), as here. The projectors
onto unit kernel vectors then form a compact set of unit-trace
matrices, which generates a closed convex cone. Without a witness,
convex separation places the identity in this cone, and
Carath\'eodory's theorem yields an NH-attaining POVM with at most
\(16\) rank-one effects, the real dimension of \(4\times4\) Hermitian
matrices. Thus NH is attained if and only if no witness exists. For
rank-one effects, membership in the cone is a weighted tight-frame
condition \cite{Eldar2002}.

A witness can also bound the size of the gap. Call \(W\) robust if
\(\Tr W>0\) and
\begin{equation}
 \psi^\dagger W\psi\le \kappa\,\|\psi\|\,[\psi^\dagger F(z)\psi]^{1/2}
 \quad\text{for all } z,\psi .
 \label{eq:robustwitness}
\end{equation}
Applying Eq.~\eqref{eq:robustwitness} to the eigenvectors of each
\(M_z\), and the Cauchy--Schwarz inequality first to \(\Tr(WM_z)\) and
then to the \(\mu\) integral, whose total mass is \(\Tr I_4=4\), gives
\begin{equation}
 \mathcal L-\mathcal L_{\mathrm{NH}}\ge\frac{(\Tr W)^2}{4\kappa^2}
 \label{eq:witnessgap}
\end{equation}
for every measurement.

\textit{The optimal measurement}---To find the exact optimum we sharpen
the comparison by a constant matrix.
Appendix~\ref{app:nonscalaroptimal} constructs an algebraic real matrix
\(R_\diamond\) with \(R_\diamond+R_\diamond^T=-(B_k+B_k^\dagger)\)
for which \(R_\diamond S_k^{-1}R_\diamond^T\) is diagonal; its diagonal
entries are the \(c_{i,k}\).
Put \(A_\diamond=T_{0,k}-\operatorname{diag}(c_{i,k})\) and
\(D(w)=\operatorname{diag}(1,w,w^2,w^3)\). For every \(r\ge0\)
and \(|w|=1\),
\begin{equation}
\begin{split}
 F_k(rw)-A_\diamond={}&D(w)(rS_k+R_\diamond)S_k^{-1}\\
 &\times(rS_k+R_\diamond)^TD(w)^\dagger\succeq0 .
\end{split}
 \label{eq:nonscalaroptimalfactor}
\end{equation}
Integrating against any POVM and using normalization gives
\(\int\Tr[A_\diamond M]=\Tr A_\diamond\), even though
\(A_\diamond\) need not be positive. Equation~\eqref{eq:nonscalaroptimalfactor}
therefore proves the lower bound in Eq.~\eqref{eq:nonscalargap} with no
restriction on the measurement or the estimator. Ancillas and
sequential instruments on the received copy enter through their
effective POVMs; extra encoded copies or postselection would change
the task.

The same factorization shows how to attain the bound. The matrix
\(F_k(z)-A_\diamond\) is singular only on two circles, with radii
\(r_-<r_+\), so an optimal measurement reports only points on them. At
\(z=r_sw\) its kernel is spanned by \(D(w)\nu_s\), where \(\nu_s\) is
real with positive components and \(\nu_{s,1}=1\). Positive algebraic
weights \(\alpha_s\) satisfy
\[
 \alpha_-+\alpha_+=1,\qquad
 \sum_{s=\pm}\alpha_s\nu_{s,i}^{\,2}=1\quad(1\le i\le4).
\]
The optimal reported measurements are exactly those of the form
\begin{equation}
 M_s(\dd w)=D(w)\nu_s\nu_s^TD(w)^\dagger\mu_s(\dd w),
 \label{eq:mainoptimalface}
\end{equation}
on \(z=r_sw\), \(|w|=1\), where the positive measures \(\mu_s\)
have masses \(\alpha_s\). Their first two Fourier moments vanish,
and their third moments obey
\[
 \nu_{-,4}\int w^3\mu_-(\dd w)+
 \nu_{+,4}\int w^3\mu_+(\dd w)=0 .
\]
The weights fix the diagonal of \(\int M=I_4\) and the phase moments
cancel its off-diagonal entries (Appendix~\ref{app:seven}). Since each
effect lies in the kernel at its own report, the lower bound is
attained and is the exact optimum over all POVMs.

\textit{Why seven outcomes are needed}---The phases on each circle
must be rich enough to cancel the off-diagonal entries. Because the
first and second moments vanish, the Gram matrix of the functions
\(1,w,w^2\) under each normalized circle measure is \(I_3\). It has
rank three, so a finite optimal measurement uses at least three
outcomes on each circle. With exactly three, the phases must form an
equilateral triple with equal weights, whose normalized third moment
has modulus one. Two such triples could satisfy the third-moment
condition only if \(\alpha_-\nu_{-,4}=\alpha_+\nu_{+,4}\), and the
certified algebraic solution violates this equality. Six outcomes are
therefore not enough.

Seven are. Place an equilateral triple on the smaller circle. The
larger circle then needs a normalized third moment of modulus
\(\alpha_-\nu_{-,4}/(\alpha_+\nu_{+,4})<1\) together with vanishing
first and second moments, and a positive measure on two
complex-conjugate pairs of phases provides it (Appendix~\ref{app:seven}
and Fig.~\ref{fig:readout}). This gives a seven-outcome optimum, while
the counting argument excludes every smaller finite measurement,
including randomized reports. We count nonzero effects; measurements
supported on several orbits also occur in covariant estimation
\cite{Chiribella2006,Calsamiglia2009}.

\textit{The cost of projective readout}---Orthogonal readout adds an
algebraic constraint. For projections \(P_i\) with complex
reports \(z_i\), the operator \(Z=\sum_i z_iP_i\) is normal,
\(ZZ^\dagger=Z^\dagger Z\), and every normal \(Z\) arises this way. Its
excess risk is a weighted quadratic penalty for the distance between
\(Z\) and the non-normal ladder \(C\),
\[
 \mathcal L-\mathcal L_{\mathrm{NH},k}=q_U(Z-C).
\]
Writing \(Z=\left(\begin{smallmatrix}A&b\\c^\dagger&d\end{smallmatrix}\right)\),
normality requires
\(AA^\dagger-A^\dagger A+bb^\dagger=cc^\dagger\), which has rank at most
one. At the target ladder the left side equals
\(\operatorname{diag}(1,3,5)\), of rank three. Bounding the weighted
perturbation needed to remove this mismatch gives
\begin{equation}
 \mathcal L_{\mathrm{PVM},k}\ge
 \mathcal L_{\mathrm{NH},k}+\frac{112p}{165}
 >\mathcal L_{\min,k}+\frac{25}{192}.
 \label{eq:mainpvmpenalty}
\end{equation}
The proof in Appendix~\ref{app:pvm} covers all complex bases,
coarse-grained projectors, reporting rules, and parameter-independent
classical mixtures of single-copy settings. Related tools include
normal completions \cite{Kaliuzhnyi2009,Wasson2013}, the normal
Procrustes problem \cite{Bierly2026}, and Bayesian readout
optimization \cite{Kaubruegger2023}.

The exact projective optimum has a simple form. With the entries
\(\beta_i\) of \(B_k\), put
\(D_0=p+q+t\), \(D_2=2p+q\), and \(\delta=t-p\).
The mixing ratio \(h_*\) is the unique root on the indicated branch:
\[
 \begin{gathered}
 (\beta_1D_0-D_2\beta_3h)^2(1+h^2)=\beta_2^2\delta^2h^2,\\
 D_2\beta_3h>\beta_1D_0.
 \end{gathered}
\]
Define \(x_*=h_*/\sqrt{1+h_*^2}\),
\(y_*=1/\sqrt{1+h_*^2}\), and \(\omega=e^{2\pi i/3}\).
An optimal basis is then
\[
 \begin{gathered}
 v_j=\frac{(x_*,\omega^j,\omega^{2j},y_*)^T}{\sqrt3},\quad j=0,1,2,\\
 v_3=(y_*,0,0,-x_*)^T.
 \end{gathered}
\]
Writing \(\tau_*=p+q+px_*^2+ty_*^2\) and
\(A_*=\beta_2+\beta_1x_*+\beta_3y_*\), its optimal reports are
\(z_j=(A_*/\tau_*)\omega^j\) and \(z_3=0\). We prove
\begin{equation}
 \mathcal L_{\mathrm{PVM},k}=100-\frac{A_*^2}{\tau_*}.
 \label{eq:mainpvmexact}
\end{equation}

To show that no basis does better, write \(s_i=\Tr(S_kP_i)\) for the
prior-averaged probability of outcome \(i\) of any orthonormal basis and
\(w_i=|\Tr(B_kP_i)|^2\); with optimal reports the risk is
\(100-\sum_iw_i/s_i\). Since every \(s_i\ge p\), we replace \(1/s\) on
\(s\ge p\) by a quadratic majorant tangent to it at \(s=\tau_*/3\), the
value at the three signal outcomes of the attaining basis. The
projectors enter the resulting polynomial through
\(R=\sum_iP_i\otimes P_i\), which obeys \(R^2=R\),
\((R^{\top_2})^2=R^{\top_2}\), and
\((R\otimes I)(I\otimes R)=\sum_iP_i^{\otimes3}\), with \(\top_2\) the
partial transpose on the second factor. From these identities,
Appendix~\ref{app:pvmexact} builds a computer-assisted positive
algebraic identity that bounds the gain for every complex basis; its
coefficients, Gram matrices, and rational-arithmetic verifiers in the
ancillary files are part of the proof. Appendices~\ref{app:pvm} and
\ref{app:pvmmoments} give separate analytic and moment bounds.

\textit{Beyond a single ladder}---To test whether the failure depends
on the transition ratio \(1:2:3\), we vary the ladder \(C_u\), with
entries just above the diagonal
\[
 \begin{gathered}
 \ell_1=\sqrt{(1-2u)/3},\qquad
 \ell_2=\sqrt{(2-2u)/3},\\
 \ell_3=1,\qquad 0\le u\le\tfrac13 .
 \end{gathered}
\]
Appendix~\ref{app:oscillatorfamily} constructs four equiprobable states
for each \(u\), population ratio \(k=S_{33}/S_{11}\in[1,2]\), and
contrast \(\eta\in(0,1/6]\). The labels are \(\pm e_1,\pm e_2\), every
state satisfies \(\rho\succeq I_4/12\), and the average state is
nonscalar for \(k>1\). Weak commutativity holds throughout this family,
but
\begin{equation}
 \mathcal L_{\min}(u,k,\eta)-\mathcal L_{\mathrm{NH}}(u,k,\eta)
 \ge\gamma\eta^2>0
 \label{eq:familygap}
\end{equation}
with \(\gamma=1/16416\). The effects required for NH equality obey
\(E_{22}=\ell_2^2E_{33}\), so \(W_u=\operatorname{diag}(0,1,-\ell_2^2,0)\)
is a normalization witness with \(\Tr W_u=1-\ell_2^2=(1+2u)/3\).
Appendix~\ref{app:familyquantitative} proves its robust
form~\eqref{eq:robustwitness} with \(\kappa^2=19/p\), \(p=S_{11}\), for
reports rescaled by \(2/\eta\). Equation~\eqref{eq:witnessgap}, times
the factor \(\eta^2/4\) from this rescaling, gives the coefficient
\(p(1-\ell_2^2)^2/304\ge\gamma\). At least \(1/3420\) of the risk
reduction predicted by NH is unattainable by any measurement; both
constants are conservative.

At \(u=0\), \(C_u\) is the truncation (compression) of the oscillator
annihilator \(\hat a/\sqrt3\) to the first four Fock levels. At
\(u=1/(m+3)\), with integer \(m\ge0\), it is the normalized compression
of the pair annihilator \(\hat a\hat b\), a standard optical SU(1,1)
generator \cite{Fabre2023}, to \(\{|n+m,n\rangle:0\le n\le3\}\). The
correspondence concerns the ladders only: the preparations are
mixtures of number states and balanced adjacent-level superpositions,
the label selects the mixture rather than a displacement or an
interferometric phase, and full rank refers to the four-level space.
On the oscillator slice \(u=0\), a two-radius, eight-effect POVM attains
the exact minimum over all measurements for every \(k\in[1,2]\) and
\(\eta\in(0,1/6]\) (Appendix~\ref{app:oscillatorfamily}). The minimal
number of outcomes and the projective optimum are established only for
the fixed model above.

\textit{Preparation noise and other priors}---The gaps survive two kinds
of preparation noise. Under the unheralded replacement channel
\(\rho\mapsto\zeta\rho+(1-\zeta)S_k\), \(0<\zeta\le1\), the optimal POVM
and PVM risks and the NH bound all obey
\(\mathcal L(\zeta)=100+\zeta^2[\mathcal L(1)-100]\); weak
commutativity, the optimal effects (with reports scaled by \(\zeta\)),
and the seven-outcome minimum are preserved. Replacing each state of
Eq.~\eqref{eq:principalprior} by any density matrix within
operator-norm distance \(2^{-16}\), with the same labels, prior, and
loss, leaves
\(\widetilde{\mathcal L}_{\min}-\widetilde{\mathcal L}_{\mathrm{NH}}>1/64\)
and \(\widetilde{\mathcal L}_{\mathrm{PVM}}-\widetilde{\mathcal L}_{\min}>1/10\).
Even the unmodified seven-outcome readout stays more than \(1/10\)
below every PVM reoptimized for the perturbed states, although such
errors need not preserve weak commutativity or exact optimality
(Appendix~\ref{app:robustness}).

Nor is the finite prior essential. The affine family
\(\rho_\theta=S_k+(\theta_1B_{1,k}+\theta_2B_{2,k})/300\) with a uniform
prior on \([-30,30]^2\) has the same \(S_k,B_{j,k}\) and
\(\rho_\theta\succeq I_4/20\); only \(\lambda\) changes, to \(600\),
adding \(500\) to every risk. The scalar average \(S=I/4\) is treated in
Appendices~\ref{app:scalarillustration}--\ref{app:optimal}. An earlier
real-entry example over \(\Q(\sqrt2)\) \cite{Wang2026preliminary}, as
corrected, shows only that NH-equality effects cannot be normalized,
not a gap for all POVMs.

\textit{Conclusion}---Bayesian weak commutativity does not guarantee
that the NH bound can be reached. In our full-rank four-level ensemble
the effects that would saturate NH cannot sum to the identity; the
true optimum needs seven outcomes, and projective readout on \(\C^4\)
costs more than seven times the NH gap. Normalization witnesses turn
this obstruction into a test: for a continuous comparison matrix that
is positive definite at large reports, NH is attained exactly when no
witness exists, and a robust witness bounds the gap from below, here across a
ladder family containing truncated oscillators. These results concern
ideal single-copy readout of finite-level systems, not hardware or
interferometric advantages. Open questions include exact risks at
other ladder shapes, the family's projective penalty, and witnesses
for phase or displacement encodings.

\begin{acknowledgments}
The author acknowledges Gewu Intelligence Lab for providing the
collaborative research environment in which this project was developed.

\textit{Use of generative AI}---OpenAI GPT-5.6 Sol, Anthropic Claude Fable 5,
Grok 4.6, OpenAI GPT-6.1 Sol, and OpenAI GPT-6 Astra contributed to the
development and preparation of this manuscript. Their combined work included
model and example construction, analytical derivations, proof and certificate
development, exact-arithmetic checking, literature analysis, physical
interpretation, manuscript organization, LaTeX drafting, and revision.
Anthropic Claude Opus 5.5 revised the final text line by line, checked the
citations against primary records, and redrew both figures. The author
directed the work, verified its content, and takes responsibility for it;
every computational step can be rechecked with the exact-arithmetic
replay checkers provided as ancillary files.
\end{acknowledgments}
\textit{Data availability}---All exact matrices, certificates, and
rational-arithmetic replay checkers are included as ancillary files.
No experimental data were used.

\clearpage
\onecolumngrid
\setcounter{secnumdepth}{1}
\appendix
\section{A scalar-average illustration}
\label{app:scalarillustration}
We begin with a maximally mixed average state, for which weak
commutativity holds automatically. This simpler model introduces the
comparison matrix used to solve the nonscalar model in the main text.
Let the only nonzero entries of a weighted ladder \(C\) be
\begin{equation}
 C_{12}=1,\qquad C_{23}=2,\qquad C_{34}=3.
 \label{eq:ladder}
\end{equation}
Its Hermitian components \(X=(C+C^\dagger)/2\) and
\(Y=(C-C^\dagger)/(2i)\) are finite-level quadratures, not canonical oscillator
position and momentum.
Put
\begin{equation}
\begin{split}
 U&=\operatorname{diag}(-1,-1,-1,1),\\
 K_\pm&=(\1_4\pm U)/8,\qquad B=CK_++K_-C,\\
 B_1&=(B+B^\dagger)/2,\qquad B_2=(B-B^\dagger)/(2i).
\end{split}
 \label{eq:shiftmoments}
\end{equation}
Thus \(B\) has superdiagonal entries \(1/4,1/2,3/2\).
For \(s=\pm1\) and \(j=1,2\), prepare one copy of
\begin{equation}
 p_{s,j}=\tfrac14,\qquad
 \theta_{s,j}=10s e_j,\qquad
 \rho_{s,j}=\1_4/4+s B_j/5.
 \label{eq:shiftprior}
\end{equation}
The classical label is not given to the receiver.
Both \(B_j\) are traceless and Hermitian; diagonal dominance gives
\(\rho_{s,j}\succeq\1_4/20\).
The average and first moments are exactly \(S=\1_4/4,B_j\), with
\(\lambda=100\). The unique posterior means are \(S_j=4B_j\).
Weak commutativity follows from \(\Tr[S_1,S_2]=0\), although the operators
themselves need not commute. Indeed, a scalar average state makes this trace
test automatic: the obstruction concerns what that test fails to detect.

\begin{theorem}[Exact Bayesian risk and strict gap]
For the ensemble \eqref{eq:shiftprior} and the loss \eqref{eq:risk},
\begin{equation}
 \mathcal L_{\mathrm{NH}}=\frac{377}{4},\qquad
 \mathcal L_{\min}=100-4f(u_*,v_*)=\frac{377}{4}+\Gamma_*.
 \label{eq:gap}
\end{equation}
The algebraic pair and rational function \(f\) are defined below and in
Appendix~\ref{app:optimal}. The exact value satisfies
\(0.03592634498992<\Gamma_*<0.03592634498993\).
An explicit eight-effect POVM attains the minimum. The matching lower bound
holds for every POVM and measurable estimator, with no bound on outcome
number or estimate range.
\end{theorem}

The terminating decimals bound an algebraic value; they are not its exact
specification. For comparison, the Fourier projectors onto
\((1,w,w^2,w^3)^T/2\), \(w\in\{1,i,-1,-i\}\), with reports \(9w/4\),
have risk \(1519/16\) and are therefore not optimal.

\subsection{Minimizing the NH expression}
For a Hermitian contraction \(-\1\preceq R\preceq\1\), define
\(K_\pm(R)=S^{1/2}(\1\pm R)S^{1/2}/2\) and
\[
 q_R(Z)=\Tr[ZK_+(R)Z^\dagger+Z^\dagger K_-(R)Z].
\]
The quadratic plus trace norm in \eqref{eq:nh} is \(\sup_R q_R(Z)\),
where \(Z=V_1+iV_2\).
For \eqref{eq:ladder},
\[
 iS^{1/2}[X,Y]S^{1/2}
 =\operatorname{diag}(-1,-3,-5,9)/8,
\]
so \(U\) is the active sign and \eqref{eq:shiftmoments} is its stationarity
condition. For every perturbation \(E\), the active branch minus the linear
term changes by \(q_U(E)\ge0\). The supremum is no smaller than that branch
and agrees with it at \(C\). This proves a \emph{global} NH minimum, without
uniqueness. In particular,
\begin{equation}
 T_0=CK_+C^\dagger+C^\dagger K_-C
     =\operatorname{diag}(0,1/4,13/4,9/4),
 \label{eq:t0}
\end{equation}
and \(\mathcal L_{\mathrm{NH}}=\lambda-\Tr T_0=377/4\).

\subsection{A lower bound for every measurement}
Group the outcomes of \(P\) by their reported estimates \(a\). This gives
a POVM \(M\) on the complex estimate plane \(z=a_1+ia_2\).
The positive comparison matrix is
\begin{equation}
 F(z)=|z|^2S-\bar zB-zB^\dagger+T_0,
 \label{eq:globalf}
\end{equation}
and direct risk expansion yields
\begin{equation}
 \mathcal L(P,a)-\mathcal L_{\mathrm{NH}}
   =\int\Tr[M(\dd z)F(z)].
 \label{eq:globaldual}
\end{equation}
There is no requirement that the measurement's first moments equal \(X,Y\).
Finite risk suffices for integrability; infinite-risk procedures obey the
bound trivially. Operator-dual formulations go back to
Ref.~\cite{Holevo1973} and are used for the Bayesian NH bound in
Ref.~\cite{Albarelli2026}, alongside distinct conic formulations of
local bounds \cite{Hayashi2023}.

A simple rational witness is the real matrix
\begin{equation}
 G=\begin{pmatrix}
 0&-1/16&0&2/47\\
 -3/16&0&1/94&0\\
 0&-24/47&0&-3/4\\
 -2/47&0&-3/4&0
 \end{pmatrix}.
 \label{eq:g}
\end{equation}
It satisfies \(G+G^T=-(B+B^\dagger)\), and \(GG^T\) is diagonal.
Consequently
\begin{equation}
 \begin{aligned}
 A&=T_0-4GG^T\\
  &=\frac1{141376}\operatorname{diag}(-3233,15399,-6080,-1024),\\
 \Tr A&=\gamma=\frac{2531}{70688}.
 \end{aligned}
 \label{eq:a}
\end{equation}
For \(z=rw\), \(r\ge0\), \(|w|=1\), put
\(D(w)=\operatorname{diag}(1,w,w^2,w^3)\) and \(Q(r)=r\1_4/2+2G\).
The following identity holds over the entire estimate plane:
\begin{equation}
 F(rw)-A=D(w)Q(r)Q(r)^TD(w)^\dagger\succeq0.
 \label{eq:factor}
\end{equation}
At the origin take \(r=0,w=1\).
This is a polynomial coefficient identity, not a sampled positivity test.
Although \(A\) is indefinite, POVM normalization gives
\[
 \int\Tr[M(\dd z)A]=\Tr A.
\]
Integrating \eqref{eq:factor} in \eqref{eq:globaldual} proves the simple
rational lower bound \(\mathcal L_{\min}-\mathcal L_{\mathrm{NH}}\ge\gamma\).
The number \(\gamma\) is a certified lower bound, not the exact excess risk.
Its scale can be compared with the NH-allowed gain
\(\lambda-\mathcal L_{\mathrm{NH}}=23/4\), giving a missed fraction of at
least \(\gamma/(23/4)\). This is a relaxation error, not a sensing advantage
or an incompatibility measure invariant under arbitrary changes of loss.
Parameter-independent ancillas, classical randomization, and sequential
instruments on the same received copy induce effective POVMs and are
included. Every abort outcome must remain part of the normalized experiment;
either conditional postselection or the use of extra parameter-encoded
copies changes the task.

\subsection{A matching optimal measurement}
The rational comparison can be improved until it is met by a measurement.
Write \((w_0,m_0,t_0)=(1/4,1/2,3/2)\), and define
\begin{equation}
\begin{split}
 d&=v(t_0+v)-u(w_0+u),\\
 a&=u m_0(t_0+v)/d,\qquad b=u m_0(w_0+u)/d,\\
 G(u,v)&=\begin{pmatrix}
 0&u&0&a\\-w_0-u&0&b&0\\
 0&-m_0-b&0&v\\-a&0&-t_0-v&0
 \end{pmatrix}.
\end{split}
 \label{eq:gramfamily}
\end{equation}
Put \(f(u,v)=\|G(u,v)\|_F^2\).
The selected pair \((u_*,v_*)\) is the unique stationary point of \(f\) in
the rational rectangle
\[
 \begin{gathered}
 -.06554650<u<-.06554649,\\
 -.75260404<v<-.75260402.
 \end{gathered}
\]
Appendix~\ref{app:optimal} fixes its algebraic branch and proves existence,
nonvanishing denominators and the exact normalization identities.
Set \(G_*=G(u_*,v_*)\), \(c_i=4(G_*G_*^T)_{ii}\),
\(A_*=T_0-\operatorname{diag}(c_i)\), and
\(\Gamma_*=\Tr A_*=23/4-4f(u_*,v_*)\).
The same coefficient identity gives, for every \(z=rw\),
\begin{equation}
 F(rw)-A_*=D(w)(rI/2+2G_*)(rI/2+2G_*)^TD(w)^\dagger\succeq0.
 \label{eq:optimalfactor}
\end{equation}
Hence every experiment has risk at least \(100-4f(u_*,v_*)\).

There are two positive radii \(r_-<r_+\) at which the radial matrix
\(F(r)-A_*\) is singular. Its real kernel vectors \(\nu_-,\nu_+\) are
fixed with first component one, and positive weights \(\alpha_-,\alpha_+\)
satisfy
\[
 \alpha_-+\alpha_+=1,\qquad
 \alpha_-\nu_{-,i}^2+\alpha_+\nu_{+,i}^2=1\quad(1\le i\le4).
\]
All these quantities are explicitly algebraic in Appendix~\ref{app:optimal}.
For each sign \(s\) and fourth root of unity \(w\), use
\begin{equation}
 M_{s,w}=\frac{\alpha_s}{4}D(w)\nu_s\nu_s^TD(w)^\dagger,
 \qquad z_{s,w}=r_s w.
 \label{eq:optimalpovm}
\end{equation}
Summing the four phases removes every off-diagonal entry, and the displayed
balance gives \(\sum_{s,w}M_{s,w}=I_4\).
Each effect is supported in \(\ker[F(z_{s,w})-A_*]\), so its comparison
residual vanishes. This protocol meets the unrestricted lower bound and
proves Eq.~\eqref{eq:gap}. Global optimality follows from this primal--dual
equality, not from stationarity or optimization within a covariant ansatz.
The two-seed construction uses established finite-group covariance
\cite{Chiribella2006}; neither uniqueness nor minimal outcome number is claimed.

\textit{What obstructs NH equality?—}
The complete kernel locus provides a complementary interpretation.
A vector \(\psi\in\ker F(z)\) obeys
\[
 z\psi_1=\psi_2,\quad z\psi_2=2\psi_3,\quad
 z\psi_3=3\psi_4,\quad \bar z\psi_4=3\psi_3.
\]
These are the NH equality kernels \(\ker F(z)\), not the optimal-cost
kernels \(\ker[F(z)-A_*]\). At zero the former kernel is
\(\operatorname{span}(e_1)\); otherwise it is
one-dimensional and exists exactly on \(|z|=3\).
Every such vector satisfies \(9|\psi_2|^2=4|\psi_3|^2\).
All effects confined to these kernels inherit \(9M_{22}=4M_{33}\), whereas
a resolution of the identity would require \(9=4\).
This excludes equality even for an overcomplete or continuous POVM.
Kernel exclusion alone need not imply a gap to the infimum;
the uniform factor \eqref{eq:factor} supplies that stronger conclusion.

\subsection{A continuous prior with the same moments}
The same moments admit a smooth, identifiable realization.
For a uniform prior on the connected square \([-30,30]^2\), let
\begin{equation}
 p(\theta)=\frac1{3600},\qquad
 \rho_\theta=\frac{\1_4}{4}
              +\frac{\theta_1B_1+\theta_2B_2}{300}.
 \label{eq:smoothprior}
\end{equation}
Its covariance is \(300\1_2\), so its state moments remain \(S,B_j\).
Diagonal dominance gives \(\rho_\theta\succeq\1_4/20\) throughout the square.
The state map is affine and injective in the two real coordinates, and is
smooth on an open neighborhood of the support.
Here \(\lambda=600\), \(\mathcal L_{\mathrm{NH}}=2377/4\), and
\(\mathcal L_{\min}=600-4f(u_*,v_*)=2377/4+\Gamma_*\). The two parameters encode
linearly independent real and imaginary coherence directions.
The prior is uniform with a boundary, not globally smooth on \(\mathbb R^2\).

\section{Global optimum, arbitrary outcomes, and extensions}
\label{app:globalcomparison}

We first prove that the NH minimum and the measurement lower bound hold
without restricting the outcome space. Here \(S,B_j,C,U,T_0,F,G,A\) refer
to the scalar weighted-ladder model in Appendix~\ref{app:scalarillustration}.
Appendix~\ref{app:nonscalaroptimal} treats the nonscalar model used in the
main text.

\subsection{The NH minimum and measurements with arbitrary outcomes}

The NH expression is a supremum of quadratic-minus-linear functions.
We identify one that is minimized at \(C\) and equals the supremum there. For
\(Z=V_1+iV_2\), expansion gives
\[
 q_R(Z)=\Tr S(V_1^2+V_2^2)
       +\Tr\!\left[R\,iS^{1/2}[V_1,V_2]S^{1/2}\right].
\]
The dual representation of the Hermitian trace norm proves
\eqref{eq:nh}. Each \(q_R\) is a positive-semidefinite quadratic because
its two weights are positive. At \(C\), the \(U\) branch is active.
The equation \(B=CK_++K_-C\) cancels the terms linear in an arbitrary
complex perturbation \(E\):
\[
 q_U(C+E)-2\operatorname{Re}\Tr[B^\dagger(C+E)]
 =q_U(C)-2\operatorname{Re}\Tr(B^\dagger C)+q_U(E).
\]
The supremum over \(R\) is at least this branch at every \(C+E\), and
agrees with it at \(C\). Thus \(C\) minimizes the full NH expression,
not just a stationary branch.
Stationarity and quadratic homogeneity give
\(q_U(C)=\operatorname{Re}\Tr(B^\dagger C)=\Tr T_0\).

The positive dual matrix has the signed decomposition
\[
 F(z)=(zI-C)K_+(\bar zI-C^\dagger)
       +(\bar zI-C^\dagger)K_-(zI-C)\succeq0.
\]
This yields \eqref{eq:globalf}. To compare with a general measurement,
group its outcomes by the reported estimate. A randomized reporting rule
can likewise be included in the POVM through its classical Markov kernel.
The finite scalar measure \(\mu(E)=\Tr M(E)\) has total mass four;
write \(M(\dd z)=M_z\mu(\dd z)\), with \(M_z\succeq0\) almost everywhere.
Finite risk and the finite prior second moment imply a finite predictive
estimate second moment by
\(|z|^2\le2|z-\theta|^2+2|\theta|^2\).
For every full-rank average \(S\succeq s_*I\), \(s_*>0\), the predictive
measure dominates \(s_*\mu\), controlling its estimate second moment.
In the simplest model \(s_*=1/4\);
Cauchy--Schwarz controls the first moment. Expansion of squared loss is
therefore legitimate and proves \eqref{eq:globaldual}.

For the global factor, use
\(D(w)BD(w)^\dagger=\bar w B\).
The diagonal matrices \(S,T_0,A,GG^T\) commute with \(D(w)\), and
\[
 Q(r)Q(r)^T=r^2I/4+r(G+G^T)+4GG^T
           =r^2I/4-r(B+B^\dagger)+T_0-A.
\]
This proves \eqref{eq:factor}, including the origin.
Positivity implies
\(\Tr[M_z(F(z)-A)]\ge0\) almost everywhere.
The fixed matrix \(A\) is bounded and integrable, even though it is
indefinite. Normalization gives its integral as \(\Tr A\).
The resulting lower bound does not require a finite outcome set or the
existence of a minimizing measurement. Nor does it impose a first-moment
constraint on the measurement.

No density relative to Lebesgue measure is assumed: the argument covers
atomic, continuous and singular measures, including uncountable supports.
A parameter-independent ancilla and normalized sequential instruments on
the same received copy induce a normalized effective POVM. In adjoint
form, their positive outcome maps give \(P(E)=\Phi_E^*(I)\), and
trace preservation of their total instrument gives \(P(\mathcal O)=I\).
Adaptive feedforward and classical randomization are therefore included.
All failure outcomes remain normalized. Conditional postselected loss or
another parameter-encoded resource defines a different experiment.

\subsection{A nonoptimal Fourier benchmark}

For the four fourth roots of unity \(w\), the vectors
\(\psi_w=(1,w,w^2,w^3)^T/2\) are orthonormal, by the finite geometric
sum of \((w\bar v)^j\), \(0\le j\le3\).
Hence \(\sum_w\psi_w\psi_w^\dagger=I\).
They satisfy
\(\psi_w^\dagger B\psi_w=9w/16\),
\(\psi_w^\dagger S\psi_w=1/4\), and
\(\psi_w^\dagger T_0\psi_w=23/16\).
Reports \(z_w=9w/4\) give
\[
 \sum_w\psi_w^\dagger F(z_w)\psi_w=11/16.
\]
This proves the nonsharp excess-risk upper bound \(11/16\) for every realization
with the same \(S,B,T_0\). The finite-ensemble risk is \(1519/16\);
the square-prior risk is \(\lambda-\Tr T_0+11/16\).
Neither the hidden label nor a parameter-dependent measurement is used.
Appendix~\ref{app:optimal} supplies a strictly better attaining protocol;
these projectors are not optimal.

\subsection{Replacing the maximally mixed average}

For Eq.~\eqref{eq:nonscalar}, the only nonzero entries of \(B_k\) are
\[
 B_k{}_{12}=p,\qquad B_k{}_{23}=2p,\qquad B_k{}_{34}=3(q+t),
 \qquad T_{0,k}=\operatorname{diag}(0,p,4p+9t,9q).
\]
Thus \(B_{j,k}\) are traceless and Hermitian. The posterior means have
zero diagonal, respective upper entries \(h_j\) and \(-ih_j\), and
conjugate lower entries. Their Sylvester equations hold entrywise.
Their commutator gives Eq.~\eqref{eq:nonscalarwc}; the first edge
contributes zero since the first two average eigenvalues are both \(p\).
The other contributions cancel by the chosen \(t\), not by an automatic
trace identity for nonscalar averages.

The signed commutator at the unchanged \(C\) is diagonal, with entries
\(-p/2,-3p/2,-5q/2,9t/2\). All \(p,q,t\) are positive, so its active
sign remains \(U\). The weights \(K_{\pm,k}\) are positive and obey
\(B_k=CK_{+,k}+K_{-,k}C\). The active-branch proof applies to every
complex perturbation, not only weighted ladders, yielding the
unrestricted global NH minimum \(\lambda-\Tr T_{0,k}\).

The four equally weighted preparations \(S_k\pm B_{j,k}/5\) at
\(\pm10e_j\) have moments \(S_k,B_{j,k}\). The square realization follows
from covariance \(300I_2\). For the specified rational \(k\), exact
diagonal dominance gives \(\rho_\theta\succeq I/20\) in both cases,
throughout the square in the continuous case. The independent real and
imaginary coherence directions preserve identifiability and smoothness
on a neighborhood of the support.

To cover every reporting rule, let \(K\) be the closed convex hull of
the prior support. Euclidean metric projection \(\Pi_K\) satisfies
\(\|\Pi_K(a)-\theta\|\le\|a-\theta\|\) for every \(\theta\in K\),
by its variational inequality. Replacing each report by \(\Pi_K(a)\),
also in a randomized rule, never increases risk. Thus every original
strategy has risk at least that of a strategy reporting in \(K\).
There is no conditioning or truncation of the POVM.

The finite-prior hull has \(|z|\le10\); the square has
\(|z|^2\le1800\) and \(|z|\le45\).
Let \(d_S=\|S_k-S\|_{\mathrm{op}}\),
\(d_B=\|B_k-B\|_{\mathrm{op}}\), and
\(d_T=\|T_{0,k}-T_0\|_{\mathrm{op}}\).
The first and last differences are diagonal, and the middle is a
weighted shift whose norm is its largest entry modulus.
Exact rational comparisons give
\[
 d_S\le1/7000000,\qquad d_B\le3/4000000,\qquad d_T\le5/4000000.
\]
Uniformly on the projected region,
\[
 \|F_k(z)-F(z)\|_{\mathrm{op}}\le |z|^2d_S+2|z|d_B+d_T.
\]
Take \(e=100d_S+20d_B+d_T\) for the atoms or
\(e=1800d_S+90d_B+d_T\) for the square.
Since \(F(z)\succeq A\), we obtain \(F_k(z)\succeq A-eI\).
Normalized integration over all outcomes gives
\[
 \mathcal L-\mathcal L_{\mathrm{NH},k}\ge\Tr(A-eI)
 =\gamma-4e\ge1/32.
\]
The rational replay checks these outward inequalities. The same bound
holds before projection and for the unrestricted infimum.
Continuity gives sufficiently nearby \(k\) within this tuned
weak-commutativity family, not arbitrary preparation stability.

\subsection{A separate scalar depolarization path}

For the scalar-average realization and \(0<\eta\le1\),
\(S_\eta=S\), \(B_\eta=\eta B\), and \(C_\eta=\eta C\).
The active sign remains \(U\), so
\(T_{0,\eta}=\eta^2T_0\) and
\(\mathcal L_{\mathrm{NH},\eta}=\lambda-\eta^2\Tr T_0\).
The global identity
\[
 F_\eta(z)=\eta^2F(z/\eta)\succeq\eta^2 A
\]
gives the elementary gap at least \(\eta^2\gamma\).
The Fourier effects and reports \(\eta9w/4\) give excess
\(\eta^2 11/16\). Weak commutativity persists since the average remains
scalar; full rank persists under convex mixing with \(I/4\).
At \(\eta=0\), no outcome carries parameter information and the centered
prior makes the zero report optimal:
\(\mathcal L_{\min}=\mathcal L_{\mathrm{NH}}=\lambda\).
Appendix~\ref{app:optimal} sharpens this to exact excess \(\eta^2\Gamma_*\).
This is a statement about the scalar path only.

\subsection{The complete equality-kernel locus of the scalar example}

The four kernel equations in Appendix~\ref{app:scalarillustration}
follow from the two positive
residual terms. At \(z=0\) they give only \(e_1\).
At \(z\ne0\), a nonzero solution has \(\psi_3\ne0\); the last two
equations force \(|z|=3\), and the first three determine all components
from \(\psi_1\). Conversely those components solve the equations on that
circle. The second equation then gives the population identity.
If equality held, the nonnegative dual integral would vanish, so \(M_z\)
would be kernel-supported almost everywhere. Integrating
\(9(M_z)_{22}=4(M_z)_{33}\) would contradict normalization.

\subsection{An absolutely continuous prior}

Each square is \(10s e_j+[-1,1]^2\); they are disjoint and each has area
four. The density \(1/16\) therefore assigns each square probability
\(1/4\). Write \(\theta=10s e_j+\eta\) on that square.
The conditional mean of \(\eta\) is zero, with
\(\mathbb E\eta_1^2=\mathbb E\eta_2^2=1/3\).
Since the state is constant there, the zeroth and first state moments are
unchanged, and \(\lambda=100+2/3=302/3\).
Equation \eqref{eq:nh} consequently gives
\(\mathcal L_{\mathrm{NH}}=1139/12\).
The same dual matrix and comparison certify the same lower bound
\(\gamma\) on excess risk. Appendix~\ref{app:optimal} gives its exact value
\(\Gamma_*\). The extra within-square variance is not encoded in the
state; it adds equally to all achievable risks and to the NH bound.
Outside the prior support the state can be defined arbitrarily as a
valid density matrix. No differentiability or injectivity is asserted.

\subsection{A smooth identifiable family on a connected square}

For \eqref{eq:smoothprior}, symmetry gives
\(\mathbb E\theta_j=0\) and
\(\mathbb E\theta_j\theta_k=300\delta_{jk}\).
Linearity and tracelessness of \(B_j\) therefore give exactly
\(\mathbb E\rho_\theta=I/4\),
\(\mathbb E\theta_j\rho_\theta=B_j\), and
\(\Tr\rho_\theta=1\).
The maximum absolute off-diagonal row sums of \(B_1\) and \(B_2\) are both
one. The triangle inequality and \(|\theta_j|\le30\) bound each
off-diagonal row sum of \(\rho_\theta\) by \(1/5\).
Its diagonal is \(1/4\), proving the stated uniform positive margin.
That strict margin persists on an open neighborhood of the square;
the affine state map is smooth there.
Since \(B_1\) is real with a nonzero \(12\) entry and \(B_2\) is purely
imaginary with a nonzero \(12\) entry, these two Hermitian directions are
linearly independent over \(\mathbb R\), proving injectivity.
The prior second moment is \(600\); all other quantities in
\eqref{eq:globalf} are unchanged. Hence the NH value is \(2377/4\), and
the same global factor yields the same excess-risk bound.
The prior is uniform on its compact square, not a claimed globally smooth
positive density on all of \(\mathbb R^2\).

\subsection{Strict separation in every higher Hilbert-space dimension}

Each prior realization above is centered, with
\(\mathbb E_\pi\theta=0\). For \(N>4\), choose \(0<q<1\) and a
parameter-independent full-rank density matrix \(\tau\) on \(\C^{N-4}\).
Set
\(\widetilde\rho_\theta=q\rho_\theta\oplus(1-q)\tau\) and
\(\widetilde A=qA\oplus0\). Then let
\(\widetilde S=qS\oplus(1-q)\tau\),
\(\widetilde B_j=qB_j\oplus0\),
\(\widetilde C=C\oplus0\), and
\(\widetilde R=U\oplus0\).
The latter is an active Hermitian contraction, and its zero block
splits the spectator population equally between the two weights,
\(\widetilde K_\pm=qK_\pm\oplus(1-q)\tau/2\).
Their stationarity equation holds blockwise, hence the lifted NH
minimum is \(\lambda-q\Tr T_0\).
Direct multiplication gives
\(\widetilde F(z)=qF(z)\oplus(1-q)|z|^2\tau\), and
\[
 \widetilde F(z)-\widetilde A
 =q[F(z)-A]\oplus(1-q)|z|^2\tau\succeq0.
\]
Its comparison trace is \(q\gamma>0\), proving the strict gap for all
POVMs, including ones that couple the blocks.
The posterior means are \(S_j\oplus0\), with weak commutator
\(q\Tr S[S_1,S_2]=0\), and every preparation remains full rank.
For example, \(q=4/(N+1)\) and \(\tau=I_{N-4}/(N-4)\) give average-state
eigenvalues \(1/(N+1)\) and \((N-3)/[(N+1)(N-4)]\), which are distinct.
Thus the higher-dimensional conclusion is not confined to scalar
average states.

\section{An algebraic optimum and an attaining measurement}
\label{app:optimal}

We determine the optimum for the scalar-average model by matching a
measurement lower bound with an explicit measurement. The construction
starts with a small rational system whose relevant root is specified
exactly below. The nonscalar model is treated separately. All terminating decimals used as interval endpoints denote
rational numbers.

\subsection{Exact branch and certificate}

Use \(G(u,v),d,a,b,f\) from Eq.~\eqref{eq:gramfamily}.
The two possibly nonzero off-diagonal row products of \(G\) are
\(u(-m_0-b)+av\) and \(a(w_0+u)-b(t_0+v)\); both vanish identically.
Thus \(GG^T\) is diagonal and \(G+G^T=-(B+B^\dagger)\) whenever \(d\ne0\).
The following fixes the pair without reference to a numerical optimizer.

\begin{lemma}[Algebraic branch certificate]
In the open rectangle
\[
 \mathcal R=(-.06554650,-.06554649)\times(-.75260404,-.75260402)
\]
there is exactly one solution of \(\partial_u f=\partial_v f=0\).
At that solution all rational functions below are defined, and the radius
and normalization predicates stated in this section hold exactly.
\end{lemma}

Here is an explicit algebraic representation and its verification.
Let \(H(\tau)=\sum_{j=0}^{19}h_j\tau^{19-j}\), with descending coefficients
\[
\begin{split}
(h_0,\ldots,h_{19})={}&(
131072,-1245184,11370496,-64700416,322347008,\\
&-1258181632,4206531584,-11721978624,27448818560,\\
&-53716943712,88531411546,-122973008797,149294842212,\\
&-170720691580,204085237692,-217657066176,156759120176,\\
&-65808870640,14355966240,-1244703600).
\end{split}
\]
There is exactly one root in \((.26218596,.26218600)\).
The certificate isolates that root more narrowly by
\[
 \tau_*=\text{the root of }H\text{ in }
 (n/10^{85},(n+1)/10^{85}),
\]
where
\[
\begin{split}
 n={}&262185980717760078672813858628124444009858668228893460\\
 &0183539745432024070490218894321
 \quad\text{(concatenation of the two displayed integer strings).}
\end{split}
\]
Set \(u_*=-\tau_*/4\) and \(v_*=\mathsf N(u_*)/\mathsf D(u_*)\).
The complete integer coefficient arrays of the degree-18 polynomials
\(\mathsf N,\mathsf D\), in descending powers of \(u\), are given by
\texttt{v\_numerator\_u\_desc} and \texttt{v\_denominator\_u\_desc}
in the ancillary file \texttt{P3349-optimal-certificate.json}.
That file also gives \(H\) and the two narrow interval endpoints as exact
rational strings. Together these four fields specify the branch fully.

A Sturm sequence over the rationals gives root count one in both intervals.
Substitution in the rational system gives \(\partial_u f=\partial_v f=0\)
by polynomial reduction modulo \(H\). The resulting rational univariate
representation (RUR) expresses the pair in terms of one algebraic root.
Interval evaluation maps
the root into \(\mathcal R\), with \(\mathsf D(u_*)\ne0\) and \(d(u_*,v_*)\ne0\).
The Hessian satisfies \(f_{uu}>0\) and
\(f_{uu}f_{vv}-f_{uv}^2>0\) throughout the closed rectangle.
The denominator \(d\) stays away from zero there, so \(f\) is smooth and
strictly convex there. This proves local uniqueness of the stationary pair,
not global minimization of \(f\) outside the rectangle.

The ancillary checker \texttt{P3349-optimal-checker.py} reproduces these exact
predicates. Its module \texttt{optimal\_exact\_arithmetic.py} implements
rational polynomial division, Sturm variations,
interval arithmetic, and first and second derivative jets.
Inverses in the quotient algebra are verified by the Euclidean algorithm
and rejected if they are nonunits; no unproved irreducibility of \(H\) is
needed. Rational intervals reject every denominator containing zero.
Thus the branch, rather than a rounded stationary point, supplies the inputs.

\subsection{The two report radii and effect directions}

Equality in the measurement lower bound requires the effects to lie in
the kernel of the comparison matrix. We now find these directions and
their allowed reports. All quantities refer to the selected pair above.
Reordering \(G_*\) by indices \((1,3,2,4)\) gives
\(\begin{pmatrix}0&R\\T&0\end{pmatrix}\), with
\[
 R=\begin{pmatrix}u_*&a_*\\-m_0-b_*&v_*\end{pmatrix},\qquad
 T=\begin{pmatrix}-w_0-u_*&b_*\\-a_*&-t_0-v_*\end{pmatrix}.
\]
Define
\[
 \sigma=16\Tr(RT),\qquad \kappa=256\det(RT),\qquad
 h(x)=x^2-\sigma x+\kappa.
\]
Exact interval evaluation proves
\(\sigma>0,\ \kappa>0,\ \sigma^2-4\kappa>0\).
Let \(x_-<x_+\) be the two roots, and \(r_s=\sqrt{x_s}>0\).
The block determinant identity is
\[
 \det(rI/2+2G_*)=h(r^2)/16.
\]
Put \(c_i=4(G_*G_*^T)_{ii}\).
For \(x=r^2\) equal to either root, define
\[
\begin{split}
 \nu_1(x)&=1,\\
 \nu_2(x)&=\frac{x/4+c_1}{r w_0},\\
 \nu_3(x)&=\frac{(x/4+c_2)(x/4+c_1)-xw_0^2}{xw_0m_0},\\
 \nu_4(x)&=\frac{(x/4+c_3)\nu_3(x)-m_0(x/4+c_1)/w_0}{r t_0}.
\end{split}
\]
The radial matrix \(N(r)=F(r)-A_*\) is tridiagonal, with diagonal
\(x/4+c_i\) and off-diagonal entries \(-r(w_0,m_0,t_0)\).
The first three row equations give precisely these recurrences; the final
one reduces to zero modulo \(h(x)\). Explicitly, with
\(n_2=x/4+c_1\) and
\(n_4=(x/4+c_3)\nu_3-m_0n_2/w_0\), that reduction is
\[
 (x/4+c_4)n_4-xt_0^2\nu_3=0\pmod{h(x)}.
\]
Consequently \(N(r_s)\nu(x_s)=0\).
These are left-kernel vectors of \(rI/2+2G_*\), not an assumed right kernel.
Write \(\nu_s=\nu(x_s)\).

\subsection{Choosing weights so the effects sum to the identity}

Since \(\kappa>0\), reduction modulo \(h\) uses
\(x^{-1}=(\sigma-x)/\kappa\).
The squared components reduce to
\(\nu_i(x)^2=a_i^{\mathrm{sq}}+b_i^{\mathrm{sq}}x\).
For the second component,
\[
 a_2^{\mathrm{sq}}=8c_1+\frac{16c_1^2\sigma}{\kappa},
 \qquad b_2^{\mathrm{sq}}=1-\frac{16c_1^2}{\kappa}.
\]
Interval evaluation excludes zero from \(b_2^{\mathrm{sq}}\).
Set \(y=(1-a_2^{\mathrm{sq}})/b_2^{\mathrm{sq}}\).
Exact reduction gives the two additional identities
\[
 a_3^{\mathrm{sq}}+b_3^{\mathrm{sq}}y=1,\qquad
 a_4^{\mathrm{sq}}+b_4^{\mathrm{sq}}y=1.
\]
For clarity, these coefficients are not the Bayesian moments \(B_1,B_2\).
An exact rational enclosure gives \(h(y)<0\), hence \(x_-<y<x_+\).
The weights
\[
 \alpha_+=\frac{y-x_-}{x_+-x_-},\qquad
 \alpha_-=\frac{x_+-y}{x_+-x_-}
\]
are strictly positive and satisfy
\(\alpha_-x_-+\alpha_+x_+=y\).
All four squared-component balances in
Appendix~\ref{app:scalarillustration} follow.
The zero reductions for the kernel and the three normalization identities,
and the strict interval predicates, are explicitly tested by the ancillary
checker. They do not rely on floating-point equality.

For \(i\ne j\), the phase sum in Eq.~\eqref{eq:optimalpovm} contains
\(\sum_{w^4=1}w^{i-j}=0\), since \(1\le|i-j|\le3\).
Its diagonal sum is one by those balances.
Thus the eight nonzero rank-one effects resolve the identity exactly.
Their supporting vectors lie in
\(\ker[F(r_sw)-A_*]\), as follows by phase conjugation of the radial kernel.
The NH equality kernels \(\ker F(z)\) are a different locus.

\subsection{The minimum risk and ensembles sharing it}

Integrating Eq.~\eqref{eq:optimalfactor} with the arbitrary-outcome argument
of the previous appendix gives
\[
 \mathcal L\ge\lambda-\sum_i c_i=\lambda-4f(u_*,v_*).
\]
For the eight effects the residual trace vanishes term by term, giving
equality. Thus this is a global optimum over all POVMs and estimators, not
only over two-seed strategies. Exact rational interval evaluation proves
\[
 .03592634498992<\Gamma_*<.03592634498993,\qquad
 94.28592634498992<\mathcal L_{\min}<94.28592634498993
\]
for the four-label ensemble. The exact risk is the algebraic expression
\(100-4f(u_*,v_*)\); the displayed decimals are only outward bounds.

Every finite-second-moment realization with the same \(S,B_j\) has
\(\mathcal L_{\min}=\lambda-4f(u_*,v_*)\) and the same attaining protocol.
This includes the connected square and the four-square density realization.
For the separate scalar depolarization path, keep the effects and multiply
all reports by \(\eta>0\); then
\[
 \mathcal L_{\min,\eta}=\lambda-4\eta^2f(u_*,v_*),\qquad
 \mathcal L_{\min,\eta}-\mathcal L_{\mathrm{NH},\eta}=\eta^2\Gamma_*.
\]
At \(\eta=0\) the zero report is optimal.

For the centered spectator lift, use comparison \(qA_*\oplus0\).
The attaining effects are \(M_{s,w}\oplus0\) and one further effect
\(0\oplus I_{N-4}\) reported at zero. The core effects are not multiplied by
the mixing weight \(q\): state probabilities already supply that factor.
They normalize to \(I_N\) and meet the full-matrix lower bound, yielding
\[
 \mathcal L_{\min,N}=\lambda-4qf(u_*,v_*),\qquad
 \mathcal L_{\min,N}-\mathcal L_{\mathrm{NH},N}=q\Gamma_*.
\]
Coupled-block competing measurements obey the same comparison.
This scalar calculation does not determine the nonscalar four-level optimum,
which is treated separately in Appendix~\ref{app:nonscalaroptimal}.
No optimizer uniqueness or outcome minimality is inferred.

\section{Exact optimum of the nonscalar four-level model}
\label{app:nonscalaroptimal}

We now adapt the scalar construction to the nonscalar average used in the
main text. Throughout, \(k=1000001/1000000\) is fixed as in
Eq.~\eqref{eq:nonscalar}; no claim is made for an arbitrary average state.
Write \(s_1=s_2=p,s_3=q,s_4=t\), and let the three upper entries of
\(B_k\) be \(w_0=p,m_0=2p,n_0=3(q+t)\).
The finite and square-prior models have the same \(S_k,B_k,T_{0,k}\);
only \(\lambda\) changes. We retain the dimensionless identity loss.

\subsection{A lower comparison at every estimate}

The factorization must now account for the unequal diagonal entries of
\(S_k\). We choose the following matrix so that its weighted row products
vanish off the diagonal.
For real \(u,v\), put
\begin{align}
 d_k&=s_1s_2v(n_0+v)-s_3s_4u(w_0+u),\nonumber\\
 a&=\frac{u m_0s_1s_4(n_0+v)}{d_k},\qquad
 b=\frac{u m_0s_3s_4(w_0+u)}{d_k},\nonumber\\
 R(u,v)&=\begin{pmatrix}
 0&u&0&a\\
 -w_0-u&0&b&0\\
 0&-m_0-b&0&v\\
 -a&0&-n_0-v&0
 \end{pmatrix}.
 \label{eq:weightedgram}
\end{align}
Whenever \(d_k\ne0\), one has \(R+R^T=-(B_k+B_k^\dagger)\).
Only the \(13\) and \(24\) entries of \(RS_k^{-1}R^T\) can be
off-diagonal. Substitution gives
\[
 -\frac{u(m_0+b)}{s_2}+\frac{av}{s_4}=0,\qquad
 \frac{a(w_0+u)}{s_1}-\frac{b(n_0+v)}{s_3}=0.
\]
Define \(c_i=(RS_k^{-1}R^T)_{ii}\) and
\(A_k(u,v)=T_{0,k}-\operatorname{diag}(c_i)\).
Expanding the weighted Gram product proves
Eq.~\eqref{eq:nonscalaroptimalfactor} with \(R(u,v)\) in place of
\(R_\diamond\), for all \(z=rw\), including \(z=0\).
The phase identity is unchanged because \(S_k,T_{0,k}\) and the diagonal
Gram matrix commute with \(D(w)\).
Consequently every normalized POVM and measurable estimator has risk at least
\(\lambda-\sum_i c_i\). The Radon--Nikodym and full-rank integrability
argument above applies verbatim with \(S_k\) in place of \(I/4\).

\subsection{The allowed reports and effect normalization}

Set \(H=RS_k^{-1}\), and reorder its indices as \(1,3,2,4\), so that
\(H=\left(\begin{smallmatrix}0&K\\L&0\end{smallmatrix}\right)\). Define
\[
 \sigma=\Tr(KL),\qquad \kappa=\det(KL),\qquad
 h(x)=x^2-\sigma x+\kappa .
\]
Block elimination, or the characteristic polynomial of \(H\), gives
\[
 \det(rS_k+R)=\det(S_k)h(r^2).
\]
If \(\sigma>0,\kappa>0,\sigma^2>4\kappa\), the two roots
\(x_-<x_+\) of \(h\) are positive. Put \(r_s=\sqrt{x_s}\).
The real tridiagonal matrix \(N(r)=F_k(r)-A_k(u,v)\) has diagonal
\(s_i r^2+c_i\) and neighboring entries \(-r(w_0,m_0,n_0)\).
At \(x=x_s\) define
\begin{align*}
 \nu_1&=1,&
 \nu_2&=\frac{s_1x+c_1}{r_s w_0},\\
 \nu_3&=\frac{(s_2x+c_2)(s_1x+c_1)-xw_0^2}{xw_0m_0},&
 \nu_4&=\frac{(s_3x+c_3)\nu_3-m_0(s_1x+c_1)/w_0}{r_s n_0}.
\end{align*}
The first three row equations fix these components.
The determinant identity
\(\det N(r)=\det(S_k)h(r^2)^2\), together with the nonzero neighboring
entries, then forces the last row equation. Equivalently,
\((r_sS_k+R)^T\nu_s=0\): these are left-null vectors of the Gram factor,
not right-null vectors.

Reduce each square modulo \(h\), writing
\(\nu_i(x)^2=\eta_i+\xi_i x\) at its roots, with
\(x^{-1}=(\sigma-x)/\kappa\). In particular,
\[
 \eta_2=\frac{2s_1c_1+c_1^2\sigma/\kappa}{w_0^2},
 \qquad
 \xi_2=\frac{s_1^2-c_1^2/\kappa}{w_0^2}.
\]
For completeness, the other rational coefficients can be evaluated without
square roots. Put
\begin{align*}
 A_3&=\frac{s_1c_2+s_2c_1-w_0^2+c_1c_2\sigma/\kappa}{w_0m_0},&
 B_3&=\frac{s_1s_2-c_1c_2/\kappa}{w_0m_0},\\
 A_4&=c_3A_3-s_3B_3\kappa-m_0c_1/w_0,&
 B_4&=s_3A_3+c_3B_3+s_3B_3\sigma-m_0s_1/w_0 .
\end{align*}
Then
\begin{align*}
 \eta_3&=A_3^2-B_3^2\kappa,&
 \xi_3&=2A_3B_3+B_3^2\sigma,\\
 \eta_4&=\frac{(A_4^2-B_4^2\kappa)\sigma/\kappa
                    +2A_4B_4+B_4^2\sigma}{n_0^2},&
 \xi_4&=-\frac{A_4^2-B_4^2\kappa}{\kappa n_0^2}.
\end{align*}
Where \(\xi_2\ne0\), let \(y=(1-\eta_2)/\xi_2\).
The required branch is a root of the two rational equations
\begin{equation}
 g_3(u,v)=\eta_3+\xi_3y-1=0,\qquad
 g_4(u,v)=\eta_4+\xi_4y-1=0.
 \label{eq:nonscalarnormalization}
\end{equation}
If also \(h(y)<0\), the weights
\[
 \alpha_+=\frac{y-x_-}{x_+-x_-},\qquad \alpha_-=1-\alpha_+
\]
are strictly positive. They satisfy
\(\alpha_-\nu_{-,i}^2+\alpha_+\nu_{+,i}^2=1\) for every \(i\);
the first component uses \(\alpha_-+\alpha_+=1\), the second the definition
of \(y\), and the remaining two Eq.~\eqref{eq:nonscalarnormalization}.
Thus the eight rank-one effects
\[
 M_{s,w}=\frac{\alpha_s}{4}D(w)\nu_s\nu_s^TD(w)^\dagger,\qquad
 z_{s,w}=r_s w,\qquad w\in\{1,i,-1,-i\},
\]
are positive and sum to \(I_4\). Each annihilates its comparison residual.
Their risk is therefore exactly \(\lambda-\sum_i c_i\), matching the
unrestricted lower bound. Covariance constructs one attaining measurement;
it does not restrict the lower-bound quantifier.

\subsection{Specifying the algebraic solution and bounding its risk}

Let the rational center be the terminating decimals
\[
 \begin{split}
 b_u&=-0.06554647804483970189007943245440558,\\
 b_v&=-0.75260434123165148908923759763752985 .
 \end{split}
\]
In Eq.~\eqref{eq:weightedgram} select the unique root
\((u_\diamond,v_\diamond)\) of Eq.~\eqref{eq:nonscalarnormalization}
in the closed box \(\mathcal B=b+[-10^{-30},10^{-30}]^2\).
This box, not the rounded approximations to a measurement, defines the branch.
We now justify existence and uniqueness.

With \(g=(g_3,g_4)^T\), calculate the exact rational matrix
\(C_0=Jg(b)^{-1}\). Rational interval evaluation on the whole box certifies
that all evaluated denominators exclude zero and that
\[
 \|I-C_0Jg(\mathcal B)\|_\infty<2\,10^{-23}<1,\qquad
 b-C_0g(b)+(I-C_0Jg(\mathcal B))(\mathcal B-b)
       \subset\operatorname{int}\mathcal B .
\]
The norm bound is the maximum absolute row-sum enclosure.
The map \(T(x)=x-C_0g(x)\) is consequently a contraction of the closed
box into itself. The mean-value formula proves the displayed image inclusion
for every point, so the contraction theorem gives exactly one fixed point.
Since \(C_0\) is invertible, that point solves \(g=0\).
The same bound makes \(Jg\) nonsingular on the box.
Clearing its nonzero rational-function denominators produces polynomial
equations over \(\mathbb Q\) with a nonsingular isolated solution.
Thus the selected coordinates, radii, weights and risk are algebraic.
No assertion of minimal polynomial degree is needed.

The whole-box certificate also verifies
\(\sigma>0,\kappa>0,\sigma^2-4\kappa>0,\xi_2\ne0,h(y)<0\), and the strict
risk bounds. With \(R_\diamond=R(u_\diamond,v_\diamond)\), they give
\[
 \begin{split}
 94.28592480080068802537609221
  &<\mathcal L_{\min,k}<94.28592480080068802537609222,\\
 0.03592633552227579562708351
  &<\Gamma_k<0.03592633552227579562708352 .
 \end{split}
\]
The first line uses \(\lambda=100\). For the square prior, \(\lambda=600\)
and the minimum risk is larger by \(500\); \(\Gamma_k\) is unchanged.
In both cases the exact definition is
\(\mathcal L_{\min,k}=\lambda-\sum_i c_i\), with the branch just specified.

The ancillary certificate \texttt{nonscalar-root-certificate.json} contains
only \(k\), the rational center and box radius.
\texttt{weighted\_exact\_checker.py} uses exact fractions, forward
differentiation and outward-rounded \(180\)-bit dyadic intervals.
\texttt{independent\_symbolic\_checker.py} instead uses the explicit
component formulas above, symbolic differentiation and outward-rounded
decimal intervals. Each independently verifies contraction, strict
self-inclusion, positive radii and mixture weights, and the risk enclosure.
Neither treats a numerical residual as proof or imports the numerical
proposal generator. A wrong model parameter is rejected by both.

\section{All optimal reported measurements and the seven-outcome requirement}
\label{app:seven}

Fix the nonscalar model \(k=1000001/1000000\) of
Eq.~\eqref{eq:nonscalar}, with the algebraic branch selected in
Appendix~\ref{app:nonscalaroptimal}. All quantities in this section refer
to that branch. The result applies to both its four-atom and square priors.
They have the same \(S_k,B_k,A_\diamond\); changing \(\lambda\) only adds
a constant to every risk. No scalar-model outcome-minimality assertion
is made.

\begin{table}[h]
\caption{Precision benchmarks for the four-state prior in
Eq.~\eqref{eq:principalprior}, with \(\lambda=100\) and dimensionless
squared error. The PVM excess is relative to the general optimum and
includes parameter-independent mixtures of fixed projective settings
on the original \(\C^4\). Projective implementations of POVMs on
larger spaces are not restricted.}
\label{tab:precisionclasses}
\begin{ruledtabular}
\begin{tabular}{ll}
Benchmark & Established result\\
\hline
NH relaxation & Strictly below achievable risk, gap \(\approx0.036\)\\
General POVM & Exact minimum; seven outcomes are minimal\\
Original-space PVM & Exact minimum, four outcomes; excess
\(\approx0.270\), analytically \(>25/192\)
\end{tabular}
\end{ruledtabular}
\end{table}

\begin{figure}[h]
\centering
\begin{tikzpicture}[font=\small,>=stealth,line cap=round]
 \definecolor{innerblue}{HTML}{0072B2}
 \definecolor{outerorange}{HTML}{D55E00}
 \draw[->,gray] (-2.15,0) -- (2.3,0) node[right,black] {\(a_1\)};
 \draw[->,gray] (0,-2.1) -- (0,2.15) node[above,black] {\(a_2\)};
 \draw[innerblue,densely dashed] (0,0) circle (.85);
 \draw[outerorange] (0,0) circle (1.7);
 \draw[innerblue!60,densely dotted] (0:.85) -- (120:.85) -- (240:.85) -- cycle;
 \draw[outerorange!60,densely dotted] (53.13:1.7) -- (-53.13:1.7);
 \draw[outerorange!60,densely dotted] (146.44:1.7) -- (-146.44:1.7);
 \draw[->,innerblue] (0,0) -- (60:.85)
  node[pos=.55,right,black] {\(r_-\)};
 \draw[->,outerorange] (0,0) -- (-100:1.7)
  node[pos=.82,left,black] {\(r_+\)};
 \foreach \a in {0,120,240}
  \fill[innerblue] (\a:.85) circle (2.8pt);
 \foreach \a in {53.13,-53.13,146.44,-146.44}
  \node[draw=outerorange,line width=.9pt,fill=white,inner sep=2.4pt]
   at (\a:1.7) {};
 \node[anchor=west,align=left] at (2.75,.75)
  {\textcolor{innerblue}{\(\bullet\)} Inner triple at the cube roots of unity,\\
   \phantom{\(\bullet\)} equal weights};
 \node[anchor=west,align=left] at (2.75,-.55)
  {\textcolor{outerorange}{\(\square\)} Outer four: two complex-conjugate pairs\\
   \phantom{\(\square\)} whose phases \(w\) have \(\mathrm{Re}\,w=x,y\) of Eq.~\eqref{eq:sevenphases}};
\end{tikzpicture}
\caption{Reports of a seven-outcome optimal measurement in the plane
\(z=a_1+ia_2\). Filled circles: equilateral triple on the inner circle
\(|z|=r_-\), at the cube roots of unity with equal weights. Open
squares: four reports on the outer circle \(|z|=r_+\), forming two
complex-conjugate pairs (dotted chords) whose cosines \(x,y\) obey
\(xy=-1/2\) and \(x+y=\rho/2\) [Eq.~\eqref{eq:sevenphases}]. The radii
and the value of \(\rho\) are drawn schematically, and marker sizes do
not represent probabilities. The effects are
\(D(w)\nu_s\nu_s^TD(w)^\dagger\) times the positive weights fixed by
Eq.~\eqref{eq:facemoments}; seven arbitrary points need not satisfy
those equations. The plot shows report coordinates, not Hilbert-space
effect directions. Generative AI assisted the figure design and TikZ
source.}
\label{fig:readout}
\end{figure}

\subsection{Characterizing all optimal reported measurements}

The lower bound determines where an optimal measurement can report and
which effect directions it can use. Normalization then determines the
allowed weights. We make these requirements explicit before counting
the outcomes.
For \(s\in\{-,+\}\), retain the positive radii \(r_s\), real left-null
vectors \(\nu_s\) normalized by \(\nu_{s,1}=1\), and positive masses
\(\alpha_s\). Write \(\mathbb T=\{w\in\C:|w|=1\}\).
The radial comparison residual \(N_s=F_k(r_s)-A_\diamond\) is
positive semidefinite and singular. Its nonzero neighboring entries
make the tridiagonal recurrence determine every null-vector component
from the first; hence its kernel is one-dimensional. Moreover,
\(tI-N_s\) is nonnegative and irreducible for sufficiently large \(t\).
Since \(N_s\succeq0\), its null vector is the Perron vector of \(tI-N_s\).
Thus every component of \(\nu_s\) is strictly positive.

Define the two coefficient determinants
\begin{align}
 \Delta_1&=\nu_{-,2}\nu_{+,2}(\nu_{+,3}-\nu_{-,3}),\nonumber\\
 \Delta_2&=\nu_{-,3}\nu_{+,2}\nu_{+,4}
                  -\nu_{+,3}\nu_{-,2}\nu_{-,4}.
 \label{eq:sevenranks}
\end{align}
Exact interval evaluation at the selected branch gives
\[
 \nu_{+,2}^{\,2}\ne\nu_{-,2}^{\,2},\qquad
 \Delta_1>0,\qquad \Delta_2>0,\qquad
 A_+>A_->0,\quad A_s=\alpha_s\nu_{s,4}.
\]
These are branch-specific facts, not assumed genericity.

\begin{theorem}[Optimal reported-measurement characterization]
A POVM on the estimate plane attains \(\mathcal L_{\min,k}\) if and only
if it is concentrated on the two circles \(z=r_sw\) and there has the form
\begin{equation}
 M_s(\dd w)=D(w)\nu_s\nu_s^TD(w)^\dagger\,\mu_s(\dd w),
 \qquad w\in\mathbb T,
 \label{eq:optimalface}
\end{equation}
where \(\mu_s\) are positive measures satisfying
\begin{align}
 \mu_s(\mathbb T)&=\alpha_s,\qquad
 m_{1,s}=m_{2,s}=0,\nonumber\\
 \nu_{-,4}m_{3,-}+\nu_{+,4}m_{3,+}&=0,\qquad
 m_{j,s}=\int_{\mathbb T}w^j\mu_s(\dd w).
 \label{eq:facemoments}
\end{align}
This includes continuous and singular measures.
\end{theorem}

\begin{proof}
The full-plane determinant is
\(\det(F_k(z)-A_\diamond)=\det(S_k)h(|z|^2)^2\).
It vanishes only on the two circles. The arbitrary-outcome risk identity
gives, for every finite-risk reported POVM,
\[
 \mathcal L-\mathcal L_{\min,k}
   =\int_{\C}\Tr[(F_k(z)-A_\diamond)M(\dd z)].
\]
Its Radon--Nikodym integrand is nonnegative. At equality it vanishes
almost everywhere. For positive matrices \(Q,E\),
\(\Tr(QE)=\|Q^{1/2}E^{1/2}\|_{\mathrm{HS}}^2=0\)
forces \(\operatorname{ran}E\subset\ker Q\).
Thus the measure is zero off the two circles, and on each circle its
density has the rank-one form \eqref{eq:optimalface}. Its \(11\) entry
defines \(\mu_s\), since \(\nu_{s,1}=1\).
This argument constrains the pushed-forward reported measurement;
it does not uniquely label raw refinements.

Let \(q_s=\mu_s(\mathbb T)\). The \(11\) and \(22\) entries of
\(\int M=I_4\) are
\[
 q_-+q_+=1,\qquad
 q_-\nu_{-,2}^{\,2}+q_+\nu_{+,2}^{\,2}=1.
\]
Their unique solution is \(q_s=\alpha_s\). The other populations
then follow from the previously proved normalization equations.
For Fourier order one, entries \(12\) and \(23\) give a homogeneous
two-by-two system with determinant \(\Delta_1\); for order two,
entries \(13\) and \(24\) give determinant \(\Delta_2\).
Consequently both first and second moments vanish separately.
Entry \(14\) is the third-moment equation in \eqref{eq:facemoments},
up to complex conjugation. The unused entry \(34\) vanishes with
the first moments. Conversely, these conditions give every diagonal
and off-diagonal entry of \(I_4\). Each effect also annihilates its
comparison residual, so it attains the global minimum.
\end{proof}

\subsection{Why six outcomes cannot attain the minimum}

Normalize the circle measures as \(\sigma_s=\mu_s/\alpha_s\) and put
\(f_{j,s}=m_{j,s}/\alpha_s\). Their first two moments vanish, so the Gram
matrix of \(1,w,w^2\) in \(L^2(\sigma_s)\) is \(I_3\).
For \(n_s\) nonzero atoms its rank is at most \(n_s\); therefore
each circle in a finite-outcome optimizer requires at least three atoms.
If \(n_s=3\), the weighted square Vandermonde matrix \(V\) obeys
\(VV^\dagger=I_3\), and is unitary.
Column norms force all three weights to be \(1/3\).
Orthogonality of distinct columns gives \(1+\tau+\tau^2=0\)
for their phase ratios. The support is therefore a rotated equilateral
triple, and \(|f_{3,s}|=1\).

An optimizer with six or fewer nonzero reports would consequently have
exactly three on each circle. The remaining equation
\(A_-f_{3,-}+A_+f_{3,+}=0\) would require \(A_-=A_+\),
contrary to the strict branch-specific inequality.
This excludes arbitrary finite report locations, not just covariant
or equally weighted ansatzes.

The same lower bound on outcome number applies to finite raw POVMs with
randomized reports. For any nonzero effect \(E\), its probability
\(\Tr(S_kE)\) is positive because \(S_k>0\).
Conditional Jensen reduces randomized squared-error reporting to its
mean; the risk difference is \(\Tr(S_kE)\) times the report variance.
At a finite global minimum this variance must be zero at every nonzero
effect, or the risk could be strictly improved. Thus optimal raw reports
are deterministic almost surely. Zero effects may be removed, and
duplicate labels do not reduce the required number of distinct reports.

\subsection{An algebraic three-plus-four measurement}

Put \(\rho=-A_-/A_+\in(-1,0)\).
On the smaller circle use the three cube roots of unity, each with
scalar weight \(\alpha_-/3\). They give
\((f_{1,-},f_{2,-},f_{3,-})=(0,0,1)\).
For the larger circle set
\begin{equation}
 x=\frac{\rho+\sqrt{\rho^2+8}}4,\qquad
 y=\frac{\rho-\sqrt{\rho^2+8}}4.
 \label{eq:sevenphases}
\end{equation}
Then \(x+y=\rho/2\), \(xy=-1/2\), \(0<x<1\), and \(-1<y<0\).
Choose its four distinct unit phases
\[
 x\pm i\sqrt{1-x^2},\qquad y\pm i\sqrt{1-y^2}.
\]
Assign each phase in the first pair scalar weight \(\alpha_+q_x/2\),
and each in the second pair weight \(\alpha_+q_y/2\), where
\[
 q_x=-\frac{y}{x-y}>0,\qquad q_y=\frac{x}{x-y}>0,\qquad q_x+q_y=1.
\]
Conjugate pairing makes the moments real. The identities \(xy=-1/2\)
and \(x+y=\rho/2\) give
\begin{align*}
 q_xx+q_yy&=0,\\
 q_x(2x^2-1)+q_y(2y^2-1)&=0,\\
 q_x(4x^3-3x)+q_y(4y^3-3y)&=\rho .
\end{align*}
Hence the third moments also cancel, \(A_-+A_+\rho=0\).
For each selected phase, take its scalar weight \(\beta_{s,w}\) and use
\[
 E_{s,w}=\beta_{s,w}D(w)\nu_s\nu_s^TD(w)^\dagger,\qquad
 z_{s,w}=r_sw.
\]
These seven nonzero rank-one effects sum exactly to \(I_4\) and attain
\(\lambda-\sum_i c_{i,k}\).
Combined with the lower bound, the minimum number of nonzero outcomes
of an optimal finite POVM is exactly seven.
The eight-effect construction remains optimal but is not minimal.
The seven-atom selection is not a \(U(1)\)-covariant measurement;
the phase symmetry of the risk moments has not restricted the optimization domain.

\subsection{A strict penalty for all at-most-six-outcome strategies}

Let \(K\) be the compact convex hull of the chosen prior support,
either the finite-prior diamond or the square.
Projecting any report onto \(K\) cannot increase its squared distance
from any parameter in that support.
Together with conditional Jensen this reduces all six-outcome strategies
to deterministic reports in \(K\).
Include zero effects and define
\[
 \mathcal L_6=\min_{\substack{E_i\succeq0,\ \sum_{i=1}^6E_i=I_4\\
                             z_i\in K,\ i=1,\ldots,6}}\mathcal L(E,z).
\]
The feasible set is compact: \(0\preceq E_i\preceq I_4\), the normalization
constraint is closed, and \(K\) is compact.
The risk is a continuous polynomial in these finite-dimensional
variables. A minimizer therefore exists. Equality
\(\mathcal L_6=\mathcal L_{\min,k}\) would contradict seven-outcome
minimality. Consequently
\begin{equation}
 \delta_6=\mathcal L_6-\mathcal L_{\min,k}>0.
 \label{eq:sixpenalty}
\end{equation}
This holds separately for each of the two priors; no numerical value or
explicit lower bound for \(\delta_6\) is asserted.

Every projective measurement on the original \(\C^4\) has at most four
nonzero projections and obeys this same strict penalty.
Parameter-independent classical randomization over fixed, single-copy
settings with at most six outcomes cannot bypass it: each conditional
setting has risk at least \(\mathcal L_{\min,k}+\delta_6\), so their
average does too. Discarding the setting flag cannot improve the optimal
squared-error risk. All outcomes are normalized and retained, with no
postselection. The statement is not an outcome bound per step of an
adaptive instrument, a restriction on an auxiliary-space projective
realization of a general POVM, or a hardware/ancilla minimum.

Projective strategies for finite-data Bayesian estimation are studied
by Law and Bern\'ad \cite{Law2026}; their construction is restricted to
PVMs and does not claim unrestricted global optimality.
Seven-outcome four-level measurements also occur in point tomography
\cite{Martinez2025}, where the target is local pure-state reconstruction
under infidelity. Here the result instead concerns a full-rank,
two-coordinate, single-copy prior-integrated quadratic-risk problem.
Neither the number seven alone nor the use of moment ranks is a new
general quantum-estimation principle.

\subsection{Exact predicates and reproducibility}

\texttt{seven\_predicate\_checker.py} verifies the selected root and the
strict component, population-rank, harmonic-rank, amplitude and phase-weight
predicates using weighted block formulas and outward dyadic intervals.
\texttt{independent\_seven\_checker.py} uses explicit component formulas,
decimal intervals, a fresh independent root replay, and seven exact symbolic
identities for the conjugate pairs and cube roots.
Both reject a changed model parameter.
Their rational square-root enclosures do not use floating-point signs.
These finite checks support the branch-specific hypotheses above;
the measure-theoretic characterization, rank equality case and compactness
argument are supplied analytically in this section.

\section{A quantitative penalty for projective readout}
\label{app:pvm}

This appendix gives an elementary explanation of the projective penalty
and an earlier feasible benchmark. Appendix~\ref{app:pvmmoments} improves
the lower bound; Appendix~\ref{app:pvmexact} proves the exact optimum
with a different mixing ratio.

We retain the fixed nonscalar model, its two priors and the identity
quadratic loss. This section concerns projective measurements on the
original \(\C^4\), not a projective realization of a general POVM on a
larger space. Bayesian comparisons between general and restricted
projective readout are established \cite{Kaubruegger2023}.
Normal completions \cite{Kaliuzhnyi2009,Wasson2013} and quantitative
joint-diagonalization bounds \cite{Glashoff2013} provide related matrix
methods. The cost below is a degenerate weighted quadratic form,
rather than the full Frobenius off-diagonal energy of a Hermitian pair.

\begin{proposition}[Certified projective-risk bracket]
Let \(\mathcal L_{\mathrm{PVM},k}\) be the infimum over all PVMs on the
original four-level system and all reporting rules. For either fixed prior,
\begin{equation}
 \mathcal L_{\mathrm{NH},k}+\frac{112p}{165}
 \le\mathcal L_{\mathrm{PVM},k}
 \le\lambda-\frac{\mathcal A_k^2}{\tau_k},
 \label{eq:pvmbracket}
\end{equation}
where
\[
 \tau_k=p+q+\frac{p+36t}{37},\qquad
 \mathcal A_k=2p+\frac{p+18(q+t)}{\sqrt{37}}.
\]
In particular,
\begin{equation}
 \mathcal L_{\mathrm{PVM},k}>\mathcal L_{\min,k}+\frac{25}{192}.
 \label{eq:pvmpenalty}
\end{equation}
The lower bounds include parameter-independent classical mixtures of
single-copy original-space PVM settings. The upper endpoint is the exact
risk of the explicit four-result PVM given below, not the exact restricted
optimum. Neither endpoint is asserted sharp.
\end{proposition}

\subsection{How projectivity constrains the risk}

Projectivity forces the matrix of complex reports to be normal. We first
express the risk as a weighted quadratic cost, then show why normality
prevents that cost from vanishing.
For deterministic complex reports \(z_i\) at orthogonal projections \(P_i\),
put \(Z=\sum_i z_iP_i\). This matrix is normal, including for degenerate
projections or coincident reports. Write
\[
 K_+=\operatorname{diag}(0,0,0,t),\qquad
 K_-=\operatorname{diag}(p,p,q,0),
\]
and retain the ladder \(C\), \(B_k=CK_++K_-C\), and \(T_{0,k}\).
For \(E=Z-C\) define
\[
 q_U(E)=\Tr(EK_+E^\dagger+E^\dagger K_-E).
\]
Expanding its cross terms gives the unrestricted identity
\begin{align*}
 &\Tr(S_kZ^\dagger Z)-2\Re\Tr(B_k^\dagger Z)
       +\Tr T_{0,k}-q_U(Z-C)\\
 &\hspace{18mm}=\Tr[K_-(Z^\dagger Z-ZZ^\dagger)] .
\end{align*}
Normality makes the right side zero. The PVM risk is
\(\lambda+\Tr(S_kZ^\dagger Z)-2\Re\Tr(B_k^\dagger Z)\); hence
\begin{equation}
 \mathcal L(P,z)-\mathcal L_{\mathrm{NH},k}=q_U(Z-C).
 \label{eq:pvmcost}
\end{equation}
No first-moment constraint on the measurement is imposed.

The general optimization framework is already the normal Procrustes
problem \cite{Bierly2026}: set
\(X_{\mathrm{in}}=S_k^{1/2}\), \(Y_{\mathrm{in}}=B_kS_k^{-1/2}\)
and minimize \(\|ZX_{\mathrm{in}}-Y_{\mathrm{in}}\|_{\mathrm F}^2\)
over normal \(Z\). For normal matrices this squared norm equals
\[
 \mathcal L(P,z)-\lambda+\Tr(B_kS_k^{-1}B_k^\dagger).
\]
Eliminating reports in an orthonormal basis \(v_i\) gives the established
gain \(\sum_i|v_i^\dagger B_kv_i|^2/(v_i^\dagger S_kv_i)\)
\cite{Bierly2026}. For scalar \(S\), the related nearest-normal
Frobenius formulation is also established \cite{Noferini2026}.
Full rank bounds \(Z\), and thus its eigenvalue reports, on bounded-cost
sublevel sets; it does not assume arbitrary reporting rules are bounded.
These frameworks do not by themselves certify a global minimum.
The result of this appendix is an elementary lower bound and a feasible benchmark.

Use the block notation
\[
 Z=\begin{pmatrix}A&b\\c^\dagger&d\end{pmatrix},\qquad
 A_0=\begin{pmatrix}0&1&0\\0&0&2\\0&0&0\end{pmatrix},\qquad
 b_0=(0,0,3)^T,
\]
and set \(D=A-A_0\), \(f=b-b_0\), and \(Q=q_U(Z-C)\).
The top-left block of normality yields
\[
 H(A,b):=AA^\dagger-A^\dagger A+bb^\dagger=cc^\dagger,
 \qquad H_0=H(A_0,b_0)=\operatorname{diag}(1,3,5).
\]
Here \(p<q,t\). The weighted entry expansion gives
\[
 Q=\sum_{i=1}^3s_i\|(Z-C)_{i,\cdot}\|^2
             +t\|(Z-C)_{\cdot,4}\|^2
 \ge p\|D\|_{\mathrm F}^2+2p\|f\|^2 .
\]
The unpenalized \(c\)-row is not bounded by this degenerate cost.

\subsection{A direction-dependent rank obstruction}

Choose a rank-two orthogonal projection \(P\) with \(Pc=0\).
If \(c=0\), any such projection works. Write \(P=I_3-vv^\dagger\),
\(\|v\|=1\), and \(u_i=|v_i|^2\), so \(\sum_i u_i=1\).
Then \(\Tr(PH)=0\) and
\[
 \Tr(PH_0)=4+4u_1+2u_2.
\]
Retaining this direction dependence is useful. In the same direction,
\begin{align*}
 \|[P,A_0]\|_{\mathrm F}^2
 &=v^\dagger(A_0A_0^\dagger+A_0^\dagger A_0)v
                   -2|v^\dagger A_0v|^2\\
 &\le u_1+5u_2+4u_3,\qquad
 \|Pb_0\|^2=9(1-u_3).
\end{align*}
The linear part of \(\Tr[P(H-H_0)]\) is
\[
 2\Re\Tr(D^\dagger[P,A_0])+2\Re(f^\dagger Pb_0).
\]
Weighted Cauchy--Schwarz bounds it below by
\[
 -2\sqrt{\mathcal X(v)\vartheta},\qquad
 \vartheta=Q/p,\qquad
 \mathcal X(v)=4+\tfrac32u_1+\tfrac{11}{2}u_2.
\]
The quadratic part satisfies
\[
 \Tr[P(DD^\dagger-D^\dagger D+ff^\dagger)]
       \ge-\|D\|_{\mathrm F}^2\ge-\vartheta .
\]
Consequently
\begin{equation}
 0\ge4+4u_1+2u_2-2\sqrt{\mathcal X(v)\vartheta}-\vartheta.
 \label{eq:pvmbarrier}
\end{equation}
Young's inequality with \(\epsilon=4/11\) gives
\(2\sqrt{\mathcal X\vartheta}\le(4/11)\mathcal X+(11/4)\vartheta\).
Thus
\[
 0\ge\frac{28}{11}+\frac{38}{11}u_1-\frac{15}{4}\vartheta,
 \qquad Q\ge\frac{112p}{165}.
\]
This uniform nonstrict lower bound also bounds the infimum.
The exact model gives \(p>55/224\), hence \(112p/165>1/6\).
Appendix~\ref{app:nonscalaroptimal} gives \(\Gamma_k<7/192\).
Subtracting this excess above NH proves \eqref{eq:pvmpenalty} because
\(1/6-7/192=25/192\). In particular, this refines the simpler
\(3/64\) separation without solving the restricted optimization.

For every nonzero PVM effect, \(\Tr(S_kP_i)>0\).
Conditional Jensen replaces a randomized report by its mean without
increasing risk; infinite-risk procedures obey the bound trivially.
Parameter-independent choice of a fixed single-copy PVM setting preserves
the uniform barrier on averaging. Forgetting that setting cannot improve
Bayes risk. Auxiliary-space projections, a per-step outcome restriction
on an adaptive instrument, and postselection are not the comparison class.
This penalty does not quantify the larger class of all at-most-six-outcome
general POVMs in Appendix~\ref{app:seven}.

\subsection{An exact four-result projective benchmark}

Let \(\omega=e^{2\pi i/3}\) and choose the orthonormal basis
\[
 \xi=\frac{e_1+6e_4}{\sqrt{37}},\qquad
 \eta=\frac{6e_1-e_4}{\sqrt{37}},\qquad
 \psi_j=\frac{\xi+\omega^je_2+\omega^{2j}e_3}{\sqrt3}
 \quad(j=0,1,2),
\]
consisting of the three \(\psi_j\) and \(\eta\).
Their rank-one projectors form a normalized four-result PVM.
The predictive probabilities and complex first moments are
\[
 \psi_j^\dagger S_k\psi_j=\tau_k/3,\qquad
 \psi_j^\dagger B_k\psi_j=\mathcal A_k\omega^j/3.
\]
The fourth probability is \((36p+t)/37>0\), and its first moment is zero.
Use posterior-mean reports \(\mathcal A_k\omega^j/\tau_k\) and \(0\),
respectively. The fourth outcome is retained, not postselected away.
The attained risk is exactly
\begin{equation}
 \mathcal L_{\mathrm{trial},k}
       =\lambda-\mathcal A_k^2/\tau_k\in\Q(\sqrt{37}).
 \label{eq:pvmtrial}
\end{equation}
Measurement entries also contain the cube root of unity; the risk's
quadratic field is not a restriction to real measurement entries.
The convenient mixing ratio \(1:6\) is a strictly suboptimal benchmark;
the exact optimum is given in Appendix~\ref{app:pvmexact}.

For \(\lambda=100\), the exact lower endpoint is
\[
 \mathcal L_{\mathrm{NH},k}+\frac{112p}{165}
   =\frac{74780508814454731109009}{792001166000594000099}
   >94.419695354840734919600705,
\]
and two independent rational enclosures give
\[
 94.555744248543274360535112
 <\mathcal L_{\mathrm{trial},k}
 <94.555744248543274360535113.
\]
Thus \(94.41969535<\mathcal L_{\mathrm{PVM},k}<94.55574425\).
The four Fourier vectors \((1,w,w^2,w^3)^T/2\),
\(w\in\{1,i,-1,-i\}\), with posterior reports \(3(1-p)w\), instead have
risk \(\lambda-9(1-p)^2>\mathcal L_{\mathrm{trial},k}\).
The same projectors and reports apply to both priors; changing \(\lambda\)
adds \(500\) to their total risks. This is a certified bracket, not an
exact PVM optimum.

Appendix~\ref{app:pvmmoments} sharpens this lower endpoint using a
separate exact moment certificate. The elementary barrier and explicit
upper protocol in this section remain unchanged. Appendix~\ref{app:pvmexact}
matches a stronger global bound with an attaining measurement.

\texttt{pvm\_bracket\_checker.py} implements exact arithmetic in
\(\Q(\sqrt{37},\omega)\), constructs all four projectors and reports,
and checks the risk, Young coefficients, model floor and outward enclosures.
\texttt{independent\_pvm\_bracket\_checker.py} independently constructs the
orthonormal basis with symbolic radicals and isolates \(\sqrt{37}\)
by rational polynomial intervals, using a fresh independent root replay.
The earlier \texttt{pvm\_penalty\_checker.py} and its independently
implemented formal-polynomial counterpart also retain checks of the
normal-risk and perturbation identities. The universal projection,
Cauchy, Young and reporting arguments above are analytical.
No local nonconvex numerical minimum is used as proof.

\section{A weighted global projective bound from projector moments}
\label{app:pvmmoments}

For the same fixed nonscalar model and finite prior, we obtain
\begin{equation}
 94.5557442477<\mathcal L_{\mathrm{PVM},k}<94.555744248544 .
 \label{eq:sharppvmbracket}
\end{equation}
The lower endpoint is an exact computer-assisted certificate for every
complex orthonormal basis. The upper endpoint is an outward enclosure
of the explicit four-result protocol in Appendix~\ref{app:pvm}.
The interval is narrow, but neither its endpoints nor numerical agreement
establish an exact optimal projective measurement. Appendix~\ref{app:pvmexact}
supplies the separate matching lower bound and attaining basis.

\subsection{Necessary moments for every projective measurement}

Refining orthogonal projections into a rank-one basis and optimizing reports
cannot increase squared-error risk. It therefore suffices to lower-bound
every orthonormal basis \(v_i\) of \(\C^4\). With \(P_i=v_iv_i^\dagger\), set
\[
 R=\sum_iP_i\otimes P_i,\qquad Q=R^{\top_2},\qquad
 H=(B_k\otimes B_k^\dagger+B_k^\dagger\otimes B_k)/2.
\]
Here \(\top_2\) denotes partial transpose on the second tensor factor,
in the fixed preparation basis.
Both \(R\) and \(Q=\sum_iP_i\otimes\bar P_i\) are rank-four
orthogonal projections; \(R\) is supported on the symmetric subspace and
\(\Tr_2R=I_4\). In particular,
\begin{equation}
 R\succeq0,\quad Q\succeq0,\quad R^2=R,\quad Q^2=Q.
 \label{eq:doubleidempotency}
\end{equation}
These are necessary conditions, not a convex characterization of bases.

Put \(s_i=v_i^\dagger S_kv_i\) and \(b_i=v_i^\dagger B_kv_i\).
The \(s_i\) are the predictive probabilities of the outcomes.
Optimizing the reported estimates gives
\[
 \mathcal L(P)=\lambda-\sum_i\frac{|b_i|^2}{s_i}.
\]
Since \(pI\preceq S_k\preceq qI\), every \(s_i\) lies in \([p,q]\).
Replacing all denominators by \(p\) loses their dependence on the
measurement direction. Instead use the reciprocal secant
\begin{equation}
 \frac1{s}\le\frac{p+q-s}{pq},\qquad
 \frac{p+q-s}{pq}-\frac1s=\frac{(s-p)(q-s)}{pqs}\ge0 .
 \label{eq:reciprocalsecant}
\end{equation}
Define \(G_2=\sum_i|b_i|^2=\Tr(HR)\) and
\(G_3=\sum_i|b_i|^2s_i\). Then
\begin{equation}
 \mathcal L(P)\ge\lambda-\frac{(p+q)G_2-G_3}{pq}.
 \label{eq:momentgain}
\end{equation}
The additional term retains the state-dependent weight.

Use the normalized symmetric basis
\[
 |aa\rangle,\qquad
 (|ab\rangle+|ba\rangle)/\sqrt2\quad(0\le a<b\le3),
\]
in lexicographic order of \((a,b)\), and write \(\mathsf R\) for the
ten-by-ten matrix of \(R\) in this basis.
The basis vector indexed by \((a,b)\) has phase charge \(a+b\)
under \(D(w)\otimes D(w)\).
Average polynomial moments over this phase action and complex
conjugation. The real ladder makes the weighted objective invariant.
This averages moments of genuine bases, not bases themselves:
neither \((\mathbb E Q)^2=\mathbb E Q\) nor a symmetric optimizing
basis is assumed.

Take all monomials of degree at most two in \(\mathsf R_{AB}\)
with total charge zero. Identify commuting factors and conjugate
monomials, and let \(x\) be their real averaged values, including
\(x_{\varnothing}=1\). There are \(349\) such coordinates.
Because \(R\) is a norm-one projection,
\(|\mathsf R_{AB}|\le1\), hence
\begin{equation}
 |x_j|\le1.
 \label{eq:momentcompact}
\end{equation}
For each nonnegative charge, the moment matrix of the coordinates
\(1,\mathsf R_{AB}\) of that charge is positive semidefinite.
The constant occurs only in the charge-zero sector. Negative-charge
blocks are conjugate copies. Together with the charge blocks of
\(\mathbb E\mathsf R\) and \(\mathbb E Q\), these give \(21\)
positive-semidefinite matrices. Their sizes are, in order,
\[
 (17,14,12,8,5,2,1),\quad(1,1,2,2,2,1,1),\quad
 (1,2,3,4,3,2,1).
\]
The first family consists of averaged Gram matrices; the other two
are averages of positive matrices. Complex bases are not excluded.

The affine equations initially comprise the constant normalization,
all entries of \(\Tr_2R=I\) multiplied by monomials of degree zero
or one, and all entries of \(R^2-R=0\) and \(Q^2-Q=0\), followed by
the stated averaging. Zero rows are omitted, but dependent rows are
retained. These give \(277\) rows.
The reshape \(Q_{ab,cd}=R_{ad,cb}\) fixes the coefficients.

\subsection{The weighted denominator as a three-factor contraction}

Orthogonality gives \(P_iP_j=\delta_{ij}P_i\), and therefore
\begin{equation}
 T_3=R_{12}R_{23}=\sum_iP_i^{\otimes3},\qquad
 G_3=\Tr[(B_k\otimes B_k^\dagger\otimes S_k)T_3].
 \label{eq:thirdcontraction}
\end{equation}
Here \(R_{12}=R\otimes I\) and \(R_{23}=I\otimes R\).
This is algebraic bookkeeping for a single-copy basis, not a
three-copy measurement protocol.
In the ordinary tensor-product basis,
\begin{equation}
 (T_3)_{ijk,abc}=\sum_{f=0}^3 R_{ij,af}R_{fk,bc}.
 \label{eq:t3entries}
\end{equation}
Thus \(G_3\) is quadratic in the entries of \(\mathsf R\)
and uses the same \(349\) coordinates.

The physical \(T_3\) is positive and has symmetric support.
Impose its row and column permutation identities, by equating each entry
to the entry with both triples sorted, and its Hermitian identities,
before moment averaging. Include all resulting nonzero rows.
Together with the preceding equations these give \(Ax=b\) with \(731\)
rows. From each charge sector of the \(20\) sorted triples
\(0\le i\le j\le k\le3\), also retain the corresponding principal
submatrix of \(\mathbb E T_3\).
These are ordinary tensor-coordinate principal submatrices,
not matrices in a normalized three-particle symmetric basis.
Their sizes are
\[
 (1,1,2,3,3,3,3,2,1,1).
\]
Symmetrizing their entries gives ten real positive-semidefinite
blocks after conjugation averaging. In total there are \(31\) blocks
\(M_\ell(x)=\sum_j C_{\ell j}x_j\succeq0\).
All coefficients lie in \(\Q(\sqrt2)\).
These necessary moment conditions use established finite
polynomial-optimization machinery \cite{Lasserre2001};
no completeness or flat-extraction assertion is used.

\subsection{Bounding the coefficient residual in the dual identity}

Set \(c^Tx=-[(p+q)G_2-G_3]/(pq)\).
The ancillary file \texttt{pvm-weighted-certificate.json} specifies
\(A,b,c,C_{\ell j}\), a rational vector \(y\), and \(31\) rational
symmetric matrices \(Z_\ell\).
Exact positive LDL pivots prove \(Z_\ell\succ0\), with \(105\) pivots in total.
Define
\[
 r_j=c_j+(A^Ty)_j-\sum_\ell\Tr(C_{\ell j}Z_\ell).
\]
For every physical moment vector,
\begin{align}
 c^Tx
 &=\sum_\ell\Tr[Z_\ell M_\ell(x)]-b^Ty+r^Tx\nonumber\\
 &\ge-b^Ty-\sum_j|r_j| .
 \label{eq:residualdual}
\end{align}
The last step uses Eq.~\eqref{eq:momentcompact}.
No numerical solver tolerance is discarded.
A rational interval \([\ell,u]\), checked by
\(0<\ell<u\) and \(\ell^2<2<u^2\), encloses \(\sqrt2\).
Outward evaluation of every \(r_j\in\Q(\sqrt2)\) gives an exact
rational upper bound \(\varepsilon\ge\sum_j|r_j|\).
For the supplied certificate, \(\varepsilon<8\,10^{-10}\), and
\[
 b^Ty+\varepsilon<100-94.5557442477 .
\]
Equations~\eqref{eq:momentgain} and \eqref{eq:residualdual}
prove the strict lower endpoint of Eq.~\eqref{eq:sharppvmbracket}.
The objective already includes the factor \(1/(pq)\);
no further denominator division is taken in this last inequality.

The companion \texttt{pvm\_weighted\_checker.py} verifies the
fixed certificate's exact PSD and residual arithmetic.
The independently implemented
\texttt{independent\_pvm\_weighted\_checker.py} reconstructs every monomial,
constraint, matrix block and weighted objective coefficient from these
definitions, verifies the certificate by rational Schur elimination,
and rejects corrupted model, coefficient and positivity data.
Neither implementation needs a numerical optimization package.
The earlier, coarser \(1/p\) certificate remains reproducible with
\texttt{pvm-moment-certificate.json} and its two companion checkers.

The secant does not make the denominator exact.
Its total gain excess obeys the uniform bound
\[
 0\le
 \frac{(p+q)G_2-G_3}{pq}-\sum_i\frac{|b_i|^2}{s_i}
 \le\frac{(q-p)^2}{4p^2q}\,\|B_k\|_{\mathrm F}^2
 <3\,10^{-12}.
\]
Indeed, Eq.~\eqref{eq:reciprocalsecant} bounds each defect, and
\(\sum_i|b_i|^2\le\|B_k\|_{\mathrm F}^2\) by orthogonal projection
onto the basis-diagonal subspace.
This error estimate does not imply equality:
the three signal outcomes of the explicit protocol have
\(p<s_i<q\) and \(b_i\ne0\), so their secant defects are strictly positive.
Thus this secant certificate cannot itself be a matching proof.
Appendix~\ref{app:pvmexact} instead uses a reciprocal majorant with exact
contact at the attaining basis and a stronger positive moment identity.

The bounds extend to coarse projectors, randomized reports and
parameter-independent classical mixtures by the refinement and Jensen
arguments in Appendix~\ref{app:pvm}. The square prior adds \(500\) to
both endpoints and changes no measurement or risk difference.
No auxiliary-space projectivity restriction follows.

\section{The exact projective optimum}
\label{app:pvmexact}

We now match a lower bound over every complex orthonormal basis with an
explicit four-result measurement. Throughout this appendix, \(k=1000001/1000000\),
the preparation space is the original \(\C^4\), and the prior and loss are
those of Eq.~\eqref{eq:principalprior}. The tensor operators below encode
one readout basis; they do not supply additional encoded copies.

\subsection{An attaining basis and its exact risk}

Use \(\beta_1,\beta_2,\beta_3,D_0,D_2,\delta\) as defined in the main text. The equation
\begin{equation}
 (\beta_1D_0-D_2\beta_3h)^2(1+h^2)-\beta_2^2\delta^2h^2=0,
 \qquad h>\frac{\beta_1D_0}{D_2\beta_3},
 \label{eq:pvmquartic}
\end{equation}
selects a unique positive root \(h_*\). Indeed, on this interval the
equation is equivalent to
\((D_2\beta_3-\beta_1D_0/h)\sqrt{1+h^2}=\beta_2\delta\).
Its left side increases strictly from zero to infinity, whereas the
right side is positive. The ancillary \texttt{candidate.json} also
specifies a rational isolating interval for this root.

Set \(x_*=h_*/\sqrt{1+h_*^2}\) and
\(y_*=1/\sqrt{1+h_*^2}\). The four vectors displayed in the main text
are orthonormal: \(x_*^2+y_*^2=1\) and
\(1+\omega+\omega^2=0\) give their norms and inner products directly.
For \(P_j=v_jv_j^\dagger\), \(j=0,1,2\),
\[
 \Tr(S_kP_j)=\frac{\tau_*}{3},\qquad
 \Tr(B_kP_j)=\frac{A_*\omega^j}{3},
\]
whereas \(\Tr(B_kP_3)=0\). Completing the square separately at each
outcome gives the optimal reports stated above and the attained risk
\begin{equation}
 \mathcal L_*=100-g_*,\qquad g_*=A_*^2/\tau_*.
 \label{eq:pvmattainedrisk}
\end{equation}
No stationarity or restricted-family argument is used as a global lower
bound in this step.

All quantities needed by the bound lie in the real algebraic field
\(K=\Q[h_*]\). In particular,
\[
 y_* =\frac{D_2\beta_3h_*-\beta_1D_0}{\beta_2\delta h_*},\qquad x_*=h_*y_*.
\]
The selected branch makes \(y_*>0\), and Eq.~\eqref{eq:pvmquartic}
gives \(x_*^2+y_*^2=1\). Thus the square roots in the basis introduce
no additional field for the risk or the certificate coefficients.
The exact enclosure of the final optimum is
\begin{equation}
\begin{split}
 94.555744248543241682944116234978
 &<\mathcal L_{\mathrm{PVM},k}\\
 &<94.555744248543241682944116234979.
\end{split}
 \label{eq:pvmexactenclosure}
\end{equation}
The enclosure describes the algebraic value in Eq.~\eqref{eq:mainpvmexact};
equality of upper and lower risks follows from the proof below, not from
the width of this interval.

\subsection{A denominator bound with exact contact}

For any rank-one PVM write \(s_i=\Tr(S_kP_i)\) and
\(w_i=|\Tr(B_kP_i)|^2\). Since \(S_k\succeq pI\), \(s_i\ge p>0\).
For \(\alpha=\tau_*/3\), define
\[
 H_\alpha(s)=\frac1\alpha-\frac{s-\alpha}{\alpha^2}
                +\frac{(s-\alpha)^2}{p\alpha^2}.
\]
The exact identity
\begin{equation}
 H_\alpha(s)-\frac1s
 =\frac{(s-\alpha)^2(s-p)}{p\alpha^2s}\ge0
 \label{eq:pvmcontactmajorant}
\end{equation}
holds for every competing outcome. With
\[
 G_2=\sum_iw_i,\quad D_3=\sum_iw_i(s_i-p),\quad
 D_4=\sum_iw_i(s_i-p)^2,
\]
it gives
\begin{equation}
 \sum_i\frac{w_i}{s_i}
 \le \frac{G_2}{p}-\frac{2\alpha-p}{p\alpha^2}D_3
                         +\frac{D_4}{p\alpha^2}.
 \label{eq:pvmcontactgain}
\end{equation}
At the proposed basis the three signal probabilities equal \(\alpha\),
and the remaining \(w_i\) vanishes. Thus this inequality has exact
contact there, unlike the reciprocal secant.

\subsection{Universal moments of complex projective measurements}

Let \(R=\sum_iP_i\otimes P_i\) and \(Q=R^{\top_2}\), with the
partial transpose convention of Appendix~\ref{app:pvmmoments}.
Both are orthogonal projections. Moreover,
\[
 \Tr_2R=I,\qquad
 T_3=R_{12}R_{23}=\sum_iP_i^{\otimes3},\qquad
 T_4=R_{12}R_{23}R_{34}=\sum_iP_i^{\otimes4}.
\]
These facts hold for arbitrary complex basis vectors. The latter tensors
are positive, and their row and column indices are separately symmetric.
They express \(D_3\) and \(D_4\) as polynomials of degree two and three
in the entries of \(\mathsf R\), the matrix of \(R\) in the normalized
symmetric basis of Appendix~\ref{app:pvmmoments}.

Average these polynomial moments over
\(D(e^{i\phi})\otimes D(e^{i\phi})\) and complex conjugation.
The real ladder and diagonal \(S_k\) make all three objective components
invariant. This is an average of moment vectors of genuine complex bases,
not an assumption that a competitor is real or covariant.
For lexicographically ordered pairs \(A=(a,b)\), \(a\le b\), put
\[
 m_A=\begin{cases}1,&a=b,\\2,&a<b,\end{cases}
 \qquad X_{AB}=\frac{\mathsf R_{AB}}{\sqrt{m_Am_B}}.
\]
The ancillary model lists the real averaged monomials in these coordinates,
including the empty monomial of value one. Entries of its matrices and
equalities have rational coefficients.

The positive matrices \(M_\ell\) are principal submatrices and positive
diagonal congruences of the following universal constructions: charge
blocks of the Gram matrix of \(1,\mathsf R_{AB}\); averages of \(R\)
and \(Q\); symmetric tensor-coordinate blocks of \(T_3,T_4\); and
localizations of \(R\) and \(I-R\) by constant or diagonal coordinate
features. The additional two-by-two localizations use an arbitrary
complex coordinate feature on each diagonal and the corresponding
product in the off-diagonal entry. Positivity follows by restricting
\(R\) or \(I-R\) to those two feature-weighted coordinates, then
averaging. Taking the real part preserves positivity of these real
symmetric blocks. Explicitly, for complex coordinate features \(v,w\),
let \(V=[\bar v e_a,w e_b]\). Then
\[
 V^\dagger\mathsf R V=
 \begin{pmatrix}
 |v|^2\mathsf R_{aa}&vw\mathsf R_{ab}\\
 \overline{vw\mathsf R_{ab}}&|w|^2\mathsf R_{bb}
 \end{pmatrix}\succeq0.
\]
The same congruence applies to \(I-\mathsf R\). Neither feature must
be real, and the selected coordinates need not differ.

The equations \(A_r=0\) consist of the partial-trace identities,
\(R^2=R\), \(Q^2=Q\), and the separate permutation symmetries and
partial traces of \(T_3,T_4\), together with their listed monomial
localizations. Multiplication precedes averaging. In particular, these
are not idempotency equations for the averaged matrices.
The supplied model contains \(3,198\) positive matrix blocks and
\(17,538\) equations. Its reconstruction checks every matrix entry,
every equation and all three weighted objective components.
Only necessary conditions for projective measurements are used; no
claim that this finite relaxation characterizes all bases is required.

\subsection{An exact positive identity and global matching}

Each \(M_\ell\) is positive for every physical basis, and each \(A_r\)
vanishes for every such basis. The matrices \(N_\ell\) form congruences
of these positive blocks; the supplied \(Q_\ell\) weight their traces.
If \(M_\ell\) has size \(d_\ell\), then \(N_\ell\) is
\(d_\ell\) by \(r_\ell\) and \(Q_\ell\) is \(r_\ell\) by \(r_\ell\);
the factor file specifies these dimensions.
For these matrices \(N_\ell\) and symmetric \(Q_\ell\) over
\(K\), and multipliers \(f_r\in K\), the literal coefficient identity is
\begin{equation}
\begin{split}
 g_* -\frac{G_2}{p}+\frac{2\alpha-p}{p\alpha^2}D_3
                 -\frac{D_4}{p\alpha^2}
 &=\sum_\ell\Tr\!\left[Q_\ell N_\ell^T M_\ell N_\ell\right]
   +\sum_r f_r A_r .
\end{split}
 \label{eq:pvmexactidentity}
\end{equation}
Every coefficient is checked exactly modulo the quartic, without a
coefficient residual. Every nonempty \(Q_\ell\) is strictly positive
at the selected real root. Directed rational interval LDL factorization
certifies all \(4,551\) pivots as positive; integer-dyadic and Fraction
backends give the same result. The matrices in this positivity check are
the same matrices appearing in the exact identity.
A separate implementation also checks the complete identity and all
\(4,551\) signs. It uses a four-coefficient rational quotient,
Gaussian inverses, rational Sturm isolation and exact algebraic LDL,
without importing the preceding interval-Schur implementation.

For a physical basis, \(A_r=0\), \(M_\ell\succeq0\), and
\(N_\ell^TM_\ell N_\ell\succeq0\). Each trace on the right is therefore
nonnegative. Equations~\eqref{eq:pvmcontactgain} and
\eqref{eq:pvmexactidentity} give \(\sum_iw_i/s_i\le g_*\), and hence
\(\mathcal L(P)\ge100-g_*\) for every complex orthonormal basis.
The explicit basis attains this value, proving Eq.~\eqref{eq:mainpvmexact}.
Refinement and conditional-mean reporting extend the lower bound to
coarse projectors and randomized reports. Parameter-independent classical
mixtures of fixed settings cannot lower it, since their risks are averages
of risks already bounded below. No restriction on projective dilations
of POVMs in a larger space is inferred.

\subsection{Reproducing the proof}

This is a computer-assisted exact proof. The analytical constructions above
establish that its constraints hold for every complex basis; exact arithmetic
establishes the coefficient identity and the signs of its Gram matrices.
The full certificate data and verification code are part of the proof,
not an additional numerical test. The PDF states the identity's form rather
than printing every coefficient. The directory \texttt{anc/pvm-global/}
contains the rational model, algebraic factors, direct coefficient identity
and root specification.
The verifier \texttt{audit\_model.py} reconstructs the universal positive
operators and checks the physical identities. The independent
\texttt{verify\_identity.py} reconstructs the weighted target and every
raw coefficient, without an equality-elimination transcript. The model
audit uses the supplied operator generator; the analytic projector,
tensor and feature-congruence constructions above establish why its
constraints apply to every complex basis.
The two modes of \texttt{verify\_psd.py} certify the ordered-field signs
on that same certificate. Finally, \texttt{verify\_attainment.py}
multiplies all sixteen pairs of the four explicit projectors, checks
normalization and all four optimal reports, and encloses the achieved
risk with rational arithmetic. These checks require no numerical
optimization software. File hashes and the commands are supplied in
\texttt{SHA256SUMS.txt} and \texttt{README.txt} in that directory.
The additional \texttt{independent\_exact.py} requires GMP rational
arithmetic and implements the separate algebraic check just described.
All enclosure receipts are bound to their arithmetic dependencies.

\section{Preparation noise and stability of the precision hierarchy}
\label{app:robustness}

This section concerns the fixed four-state ensemble of
Eq.~\eqref{eq:principalprior}, with the same labels, equal prior and
identity-weight quadratic loss. We suppress the subscript \(k\).
There are two different statements: a specified noise family preserves
weak commutativity exactly, whereas arbitrary small preparation errors
preserve the risk separations but need not preserve weak commutativity.

\subsection{Unheralded replacement by the average state}

Let \(0<\zeta\le1\) and apply the quantum channel
\[
 \mathcal N_\zeta(\rho)=\zeta\rho+(1-\zeta)S .
\]
No flag identifying the replacement branch is supplied to the receiver.
The replacement state is the fixed nonscalar average \(S\), not \(I_4/4\).
Since the prior is centered, the resulting moments are
\(S_\zeta=S\), \(B_{j,\zeta}=\zeta B_j\) and \(\lambda=100\).

For any normalized POVM \(P\), use the finite scalar measure
\(\mu(\dd\omega)=\Tr P(\dd\omega)\) and its positive matrix density
\(P_\omega\). Set \(s(\omega)=\Tr SP_\omega\) and
\(b_j(\omega)=\Tr B_jP_\omega\). Full rank makes \(s>0\)
almost everywhere. Completing the square in the reports gives
\[
 \inf_a\mathcal L(P,a;\zeta)
 =100-\zeta^2\int\frac{b_1^2+b_2^2}{s}\,\dd\mu ,
 \qquad a_j^{\mathrm{opt}}=\zeta b_j/s .
\]
The posterior means lie in the convex hull of the four labels, so these
integrals are finite. This argument uses densities, not a finite-outcome
assumption. It also covers randomized reports by conditional averaging.
Consequently, for either the unrestricted POVM class or the original-space
PVM class, including parameter-independent classical mixtures,
\begin{equation}
 \mathcal L_{\mathcal C}(\zeta)
 =100+\zeta^2[\mathcal L_{\mathcal C}(1)-100].
 \label{eq:replacementscaling}
\end{equation}
The NH expression has the same scaling: substitute
\(V_j=\zeta W_j\) into Eq.~\eqref{eq:nh}, a bijection on Hermitian
pairs for positive \(\zeta\). Every quadratic and trace-norm term then
has the common factor \(\zeta^2\).
The symmetric posterior means become \(\zeta S_j\), so their averaged
commutator remains zero.

For positive \(\zeta\), maximizing the measurement gain is the same
problem as before. The optimal effects are unchanged, all optimal reports
scale by \(\zeta\), and the complete reported-measurement face in
Appendix~\ref{app:seven} is carried to its scaled copy.
Seven nonzero finite outcomes remain necessary and sufficient.
At \(\zeta=0\), all measurement effects can instead attain risk \(100\)
with zero reports; seven-outcome minimality does not persist.

\subsection{Arbitrary errors around the original ensemble}

Let \(\widetilde\rho_a\) be four density matrices satisfying
\begin{equation}
 \max_a\|\widetilde\rho_a-\rho_a\|_{\mathrm{op}}
 \le\epsilon\le2^{-16}.
 \label{eq:preparationerror}
\end{equation}
This neighborhood is around the original, unattenuated ensemble, not
uniformly around all members of the replacement-noise family.
Write \(\delta\rho_a=\widetilde\rho_a-\rho_a\).
Then \(\Tr\delta\rho_a=0\),
\(\|\delta\rho_a\|_1\le4\epsilon\), and
\(\widetilde\rho_a\succeq(1/20-\epsilon)I_4\).

Project any report onto the closed convex hull of the four labels.
Euclidean metric projection cannot increase the distance to any label,
so it cannot increase either ensemble's risk and stays in the same
measurement class. The hull has diameter \(20\).
For the clipped report, the loss effect for each label satisfies
\[
 A_a=\int\|a(\omega)-\theta_a\|^2P(\dd\omega),
 \qquad 0\preceq A_a\preceq400I_4.
\]
The trace-zero perturbation therefore obeys
\[
 |\Tr\delta\rho_a A_a|
 =|\Tr\delta\rho_a(A_a-200I_4)|
 \le200\|\delta\rho_a\|_1\le800\epsilon .
\]
Averaging and taking infima over the identical set of clipped procedures
gives the uniform comparison
\begin{equation}
 |\widetilde{\mathcal L}_{\mathcal C}-\mathcal L_{\mathcal C}|
 \le800\epsilon .
 \label{eq:riskstability}
\end{equation}
It holds for both classes above, including arbitrary outcome spaces and
classical mixtures; an attained class minimum is not assumed.

For NH we need only an upper bound on its perturbed infimum.
Keep the feasible trial \(V_1=X,V_2=Y\). Direct multiplication gives
\[
 H=i[X,Y]=\operatorname{diag}(-1/2,-3/2,-5/2,9/2),
 \qquad D=X^2+Y^2+|H|=\operatorname{diag}(1,4,9,9).
\]
For any positive average \(S'\), decomposing \(H=H_+-H_-\) and
using the trace-norm triangle inequality gives
\[
 \|S'^{1/2}HS'^{1/2}\|_1\le\Tr S'|H|.
\]
At the original diagonal \(S\) equality holds, and \(X,Y\) attain
the NH infimum. Thus, with
\(\delta S=\widetilde S-S\) and
\(\delta B_j=\widetilde B_j-B_j\),
\[
 \widetilde{\mathcal L}_{\mathrm{NH}}-\mathcal L_{\mathrm{NH}}
 \le\Tr\delta S D-2\sum_j\Tr\delta B_jV_j .
\]
Here \(\|\delta S\|_{\mathrm{op}}\le\epsilon\) and
\(\Tr\delta S=0\), whereas \(\Tr|D-5I_4|=13\).
The first term is at most \(13\epsilon\).
The four fixed labels give \(\|\delta B_j\|_{\mathrm{op}}\le5\epsilon\).
Finally \(\Tr X^2=\Tr Y^2=7\) implies
\(\|X\|_1,\|Y\|_1\le\sqrt{28}<6\).
The two linear terms cost at most \(120\epsilon\), yielding
\begin{equation}
 \widetilde{\mathcal L}_{\mathrm{NH}}
 \le\mathcal L_{\mathrm{NH}}+133\epsilon .
 \label{eq:nhstability}
\end{equation}
This is a one-sided feasible-trial estimate, not a claim that the trial
remains an optimizer.

Combining Eqs.~\eqref{eq:riskstability} and \eqref{eq:nhstability}
with the original strict bounds proves
\begin{align}
 \widetilde{\mathcal L}_{\min}-\widetilde{\mathcal L}_{\mathrm{NH}}
 &>1/32-933\epsilon\ge1115/65536>1/64,
 \label{eq:robustnhgap}\\
 \widetilde{\mathcal L}_{\mathrm{PVM}}-\widetilde{\mathcal L}_{\min}
 &>25/192-1600\epsilon\ge325/3072>1/10.
 \label{eq:robustpvmgap}
\end{align}
There is also a guarantee for the original explicit seven-outcome
protocol \((P_*,a_*)\), with both its effects and reports unchanged.
Its original optimal reports are posterior means and lie in the label
hull. The same bounded-loss comparison therefore gives
\(\widetilde{\mathcal L}(P_*,a_*)\le\mathcal L_{\min}+800\epsilon\).
Combining this with the PVM side of Eq.~\eqref{eq:riskstability} yields
\begin{equation}
 \widetilde{\mathcal L}_{\mathrm{PVM}}
 -\widetilde{\mathcal L}(P_*,a_*)
 >25/192-1600\epsilon\ge325/3072>1/10 .
 \label{eq:fixedprotocoladvantage}
\end{equation}
Thus this fixed protocol retains its advantage even when the competing
PVM is reoptimized for the perturbed preparations. No knowledge of the
individual errors is required to use the fixed protocol, provided the
stated error bound applies. Measurement effects and reporting are ideal;
errors in the readout itself are not modeled.
Neither exact weak commutativity, continued global optimality of this
protocol, exact risks, nor a seven-outcome minimum is asserted under
arbitrary preparation errors.
The tolerances are conservative mathematical bounds in the stated
dimensionless loss units, not experimental calibration specifications.
The ancillary robustness checkers reconstruct the exact matrix identities
and constants; the measure and optimization arguments are the analytical
proof above.

\section{A family containing oscillator and pair-annihilation ladders}
\label{app:oscillatorfamily}

This appendix varies both relative transition strengths and average-state
populations. It proves a strict gap above NH for all measurements
throughout the family. The oscillator slice also admits the exact
optimal readout derived below; the remaining shapes' exact risks and
the family's outcome classification are not determined.

\subsection{States, moments, and full rank}

Take \(0\le u\le1/3\), \(1\le k\le2\), and \(0<\eta\le1/6\).
The upper ladder \(C_u\) has positive entries \(\ell_1,\ell_2,1\)
defined in the main text. For this family only, set
\begin{equation}
\begin{split}
 p&=\left[2+2k-\frac{\ell_2^2(k-1)}{(1+k)^2}\right]^{-1},\qquad q=kp,\\
 t&=q-\frac{\ell_2^2p(k-1)}{(1+k)^2},\qquad S=\operatorname{diag}(p,p,q,t),\\
 K_-&=\operatorname{diag}(p,p,q,0),\qquad K_+=\operatorname{diag}(0,0,0,t),\\
 B&=C_uK_++K_-C_u,\qquad
 B_1=(B+B^\dagger)/2,\quad B_2=(B-B^\dagger)/(2i).
\end{split}
 \label{eq:familymoments}
\end{equation}
These quantities are distinct from the fixed model's moments.
The four equiprobable preparations and labels are
\begin{equation}
 \rho_{s,j}=S+s\eta B_j,\qquad \theta_{s,j}=s e_j,
 \quad s=\pm1,\ j=1,2.
 \label{eq:familypreparations}
\end{equation}
Their actual first moments are \(gB_j\), where \(g=\eta/2\),
and their second prior moment is \(\lambda=1\).

Here \(\ell_1^2\in[1/9,1/3]\),
\(\ell_2^2\in[4/9,2/3]\), and
\(\ell_2^2-\ell_1^2=1/3\).
The denominator defining \(p\) lies in \([4,6]\): subtracting 4 gives
\((k-1)[2-\ell_2^2/(1+k)^2]\), while subtracting it from 6 gives
\(2(2-k)+\ell_2^2(k-1)/(1+k)^2\). Both are nonnegative. Also
\[
 t-p=p(k-1)\left[1-\frac{\ell_2^2}{(1+k)^2}\right]\ge0.
\]
Thus \(2p+q+t=1\), \(1/6\le p\le1/4\), and \(p\le t\le q\).
For \(k>1\) the average state is nonscalar; \(k=1\) is the
scalar boundary \(S=I_4/4\).

Write the three upper entries of \(B\) as
\(\beta=(\ell_1p,\ell_2p,q+t)\), and put \(\beta_0=\beta_4=0\).
Every adjacent sum \(\beta_{i-1}+\beta_i\) is at most 1:
the two interior sums are bounded by \(2p\le1\) and
\(\ell_2p+q+t=1-(2-\ell_2)p\le1\), respectively.
Consequently \(\|B_j\|\le1/2\), and
\(\rho_{s,j}\succeq(p-\eta/2)I_4\succeq I_4/12\).
An explicit preparation decomposition is
\begin{equation}
 \rho_{s,j}=\sum_{i=1}^4 r_i|i\rangle\langle i|
 +\sum_{i=1}^3\eta\beta_i
     |\chi_i^{s,j}\rangle\langle\chi_i^{s,j}|,
 \label{eq:familymixture}
\end{equation}
where
\[
 r_i=S_{ii}-\tfrac\eta2(\beta_{i-1}+\beta_i)\ge\tfrac1{12},
 \qquad
 |\chi_i^{s,j}\rangle=(|i\rangle+s\mathrm{i}^{j-1}|i+1\rangle)/\sqrt2.
\]
The weights sum to one. The random preparation record is not supplied
to the receiver. These balanced adjacent-level superpositions are not
Glauber coherent states.

\subsection{Weak commutativity and the global NH minimum}

The actual posterior-mean operators have upper entries \(g h_i\)
and \(-ig h_i\), with
\(h=(\ell_1/2,\ell_2p/(p+q),1)\). They satisfy
\begin{equation}
 \Tr(S[S_1,S_2])
 =2ig^2\left[\frac{(p-q)\ell_2^2p^2}{(p+q)^2}+q-t\right]=0.
 \label{eq:familyweak}
\end{equation}
The cancellation follows from Eq.~\eqref{eq:familymoments};
it is not an approximation near the scalar boundary.

For a Hermitian contraction \(R\), use the quadratic form \(q_R\)
defined in the main text, now with this \(S\). The NH objective is
\(1+\sup_R q_R(Z)-2g\Re\Tr(B^\dagger Z)\).
The contraction \(U=\operatorname{diag}(-1,-1,-1,1)\) is active
at \(Z=gC_u\): indeed
\[
 i[X_u,Y_u]=-\tfrac12\operatorname{diag}
 (\ell_1^2,\ell_2^2-\ell_1^2,1-\ell_2^2,-1),
\]
where \(X_u,Y_u\) are the Hermitian components of \(C_u\).
The first three displayed diagonal magnitudes are strictly positive.
The relation \(B=C_uK_++K_-C_u\) gives, for every matrix \(E\),
\[
 q_U(gC_u+E)-2g\Re\Tr[B^\dagger(gC_u+E)]
 =-g^2\Tr T_0+q_U(E),
\]
where
\(T_0=C_uK_+C_u^\dagger+C_u^\dagger K_-C_u
=\operatorname{diag}(0,p\ell_1^2,p\ell_2^2+t,q)\).
Since \(q_U(E)\ge0\), this supporting branch bounds the objective
globally and is attained at \(gC_u\). Therefore
\begin{equation}
 \mathcal L_{\mathrm{NH}}(u,k,\eta)=1-g^2\Tr T_0.
 \label{eq:familyNH}
\end{equation}
No uniqueness of the NH minimizer is needed.

\subsection{Every complex report and every normalized POVM}

For \(w\in\C\) define
\(F(w)=|w|^2S-\bar wB-wB^\dagger+T_0\).
For every \(\psi\in\C^4\),
\begin{equation}
\begin{split}
 \psi^\dagger F(w)\psi={}&p|w\psi_1-\ell_1\psi_2|^2
 +p|w\psi_2-\ell_2\psi_3|^2\\
 &+q|w\psi_3-\psi_4|^2+t|\bar w\psi_4-\psi_3|^2.
\end{split}
 \label{eq:familyallcomplex}
\end{equation}
This proves positivity on the entire complex report plane. If \(w\ne0\)
and a nonzero \(\psi\) lies in the kernel, then \(\psi_3\ne0\):
otherwise the four residual equations force every component to vanish.
The last two equations give \(|w|=1\), and the second gives
\(|\psi_2|^2=\ell_2^2|\psi_3|^2\).
At \(w=0\) the kernel is \(\operatorname{span}(e_1)\), which
obeys the same relation. Thus every positive effect supported in any
of these kernels satisfies
\begin{equation}
 E_{22}=\ell_2^2 E_{33}.
 \label{eq:familypopulation}
\end{equation}

For the actual model the residual at a report \(z\) is
\(F_g(z)=g^2F(z/g)\). Push any measurement and its reporting rule
forward to a normalized POVM \(M\) on \(\C\). Risk expansion yields
\[
 \mathcal L(M)-\mathcal L_{\mathrm{NH}}
 =\int_{\C}\Tr[F_g(z)M(\dd z)].
\]
For finite risk, integrability follows from \(S\succeq I_4/6\);
infinite-risk procedures cannot attain NH. Relative to
\(\mu(E)=\Tr M(E)\), the POVM has a positive matrix density \(A(z)\).
Equality of risks would force \(\Tr[F_g(z)A(z)]=0\) almost
everywhere, hence \(\operatorname{range}A(z)\subseteq\ker F_g(z)\).
Equation~\eqref{eq:familypopulation}, integrated against \(\mu\),
would give \(1=\ell_2^2\), whereas \(\ell_2^2\le2/3\).
This excludes equality for arbitrary countably additive POVMs,
including continuous or singular report distributions and randomized
reporting. No reality, phase covariance or finite-support assumption
has entered the argument.

\subsection{An explicit gap for every measurement}
\label{app:familyquantitative}

The population mismatch also bounds how closely a measurement can
approach NH. Write \(a=\ell_1\), \(b=\ell_2\), and, for an arbitrary
complex report \(w\) and vector \(\psi\), put
\[
\begin{aligned}
 e_1&=w\psi_1-a\psi_2,&e_2&=w\psi_2-b\psi_3,\\
 e_3&=w\psi_3-\psi_4,&e_4&=\bar w\psi_4-\psi_3.
\end{aligned}
\]
Let \(E^2=\sum_i|e_i|^2\), \(R=\psi^\dagger F(w)\psi\), and
\(d=|\psi_2|^2-b^2|\psi_3|^2\). Equation~\eqref{eq:familyallcomplex}
gives \(R\ge pE^2\). We shall prove the one-sided estimate
\begin{equation}
 d\le\sqrt{19}\,\|\psi\|E
 \le\sqrt{19/p}\,\|\psi\|\sqrt R .
 \label{eq:familydefectbound}
\end{equation}
No bound on \(|d|\) is required.

Set \(\rho=|w|^2\) and \(\rho_0=7/25\). The residuals obey
\[
 \bar w e_3+e_4=(\rho-1)\psi_3,\qquad
 a|\psi_2|^2=\Re[(w\psi_1-e_1)\bar\psi_2].
\]
For \(\rho\le\rho_0\), first take absolute values in the second identity:
\(a|\psi_2|^2\le|e_1||\psi_2|+|\psi_1||w\psi_2|\).
Then use \(|w\psi_2|\le b|\psi_3|+|e_2|\) and the first identity to obtain
\[
 d\le\frac1a\left[|\psi_2||e_1|+
 |\psi_1|\left(|e_2|+
 \frac{b\sqrt\rho|e_3|+b|e_4|}{1-\rho}\right)\right].
\]
The corresponding two-row feature matrix has disjoint row supports.
Its squared operator norm is
\[
 \frac{1+b^2(1+\rho)/(1-\rho)^2}{a^2}
 \le9+\frac{4(1+\rho_0)}{(1-\rho_0)^2}
 =\frac{1529}{81}<19.
\]
Here \(a^{-2}\le9\), \(b^2/a^2\le4\), and
\((1+\rho)/(1-\rho)^2\) increases on \([0,\rho_0]\).

For \(\rho\ge\rho_0\), use instead the exact identity
\[
 \rho d=-b^2\Re[(\bar w e_3+e_4)\bar\psi_3]
       +\Re[e_2(b\bar\psi_3+\bar w\bar\psi_2)].
\]
It implies
\[
 d\le (|\psi_2|,|\psi_3|)
 \begin{pmatrix}
 \rho^{-1/2}&0&0\\
 b/\rho&b^2/\sqrt\rho&b^2/\rho
 \end{pmatrix}
 \begin{pmatrix}|e_2|\\|e_3|\\|e_4|\end{pmatrix}.
\]
Call this nonnegative matrix \(K(\rho,b)\). Its entries decrease
with \(\rho\) and increase with \(b\), so its operator norm is at
most that of \(K_0=K(7/25,\sqrt{2/3})\). This comparison follows by
applying the matrices to the componentwise absolute value of a vector;
entrywise order is not being used as a positive-semidefinite order.
The leading principal minor and determinant of
\(19I_2-K_0K_0^T\) are, respectively,
\[
 \frac{108}{7}>0,\qquad \frac{20194}{1029}>0.
\]
Thus \(\|K_0\|<\sqrt{19}\), completing
Eq.~\eqref{eq:familydefectbound} on the entire complex plane.

Put \(Q_b=\operatorname{diag}(0,1,-b^2,0)\). Spectral decomposition
and Cauchy--Schwarz extend the one-sided bound to every positive matrix
\(A\):
\[
 \Tr(Q_bA)\le\sqrt{19/p}
       \sqrt{\Tr A\,\Tr[F(w)A]}.
\]
For any normalized POVM \(M\), rescale reports by \(z=gw\) and
use its density with respect to \(\mu=\Tr M\). Normalization gives
\(\int\Tr(Q_bA)\dd\mu=1-b^2>0\) and \(\mu(\C)=4\).
Integrating first and only then squaring yields
\[
 (1-b^2)^2\le\frac{76}{p}
          \int\Tr[F(w)M(\dd w)].
\]
Since \(F_g(z)=g^2F(z/g)\) and \(g=\eta/2\), every measurement obeys
\begin{equation}
 \mathcal L-\mathcal L_{\mathrm{NH}}
 \ge\frac{p(1-b^2)^2}{304}\eta^2
 \ge\frac{\eta^2}{16416}.
 \label{eq:familyexplicitgap}
\end{equation}
The argument applies to unbounded finite-risk reports and continuous or
singular POVMs; infinite-risk procedures satisfy the bound trivially.
It does not require phase covariance or finite support.

There is also a contrast-independent relative statement. With
\(T=\Tr T_0=1-2p+p(a^2+b^2)\), positivity is immediate from
\(T=p(a^2+b^2)+q+t\). Also \(a^2+b^2=1-4u/3\le1\), so
\(T\le1-p\le5/6\).
Since \(1-\mathcal L_{\mathrm{NH}}=g^2T\),
\begin{equation}
 \frac{\mathcal L_{\min}-\mathcal L_{\mathrm{NH}}}
      {1-\mathcal L_{\mathrm{NH}}}
 \ge\frac{p(1-b^2)^2}{76T}\ge\frac1{3420}.
 \label{eq:familyrelativegap}
\end{equation}
Thus a fixed fraction of the risk reduction predicted by NH is
unattainable throughout this family. The coefficients are conservative
lower bounds, not optimal constants or exact minimum risks.
The unscaled gap vanishes at \(\eta=0\), which is excluded.

The ancillary scripts \texttt{verify\_gap.py} and
\texttt{independent\_gap.py} check the residual identities and rational
endpoint inequalities by symbolic algebra and, independently, sparse
Gaussian-rational polynomial arithmetic. A wrong conjugation is
rejected; replacing 19 by 18 fails the small-radius endpoint test.

\subsection{Optical instances and the meaning of the compression}

Let \(\Pi_4\) project onto the first four single-mode Fock states.
At \(u=0\),
\[
 C_0=\left.\Pi_4\hat a\Pi_4/\sqrt3\right|_{\operatorname{range}\Pi_4}.
\]
For an integer \(m\ge0\), let \(\Pi_{m,4}\) project onto
\(\{|n+m,n\rangle:0\le n\le3\}\).
Since \(\hat a\hat b|n+m,n\rangle
=\sqrt{n(n+m)}|n-1+m,n-1\rangle\),
\[
 C_{1/(m+3)}=
 \left.\frac{\Pi_{m,4}\hat a\hat b\Pi_{m,4}}{\sqrt{3(m+3)}}
 \right|_{\operatorname{range}\Pi_{m,4}}.
\]
The normalized \(1:2:3\) ladder occurs at \(m=0\); its matrix
coefficients approach the oscillator shape as \(m\) grows. Only this
discrete sequence is identified with integer number-difference sectors.
Other \(u\) interpolate the relative transition strengths. The standard
uncompressed SU(1,1) pair realization is given in Ref.~\cite{Fabre2023},
Eqs.~(2.1)--(2.5).

Compression changes commutation relations at the highest retained
level. It does not produce a finite-dimensional unitary SU(1,1)
representation or canonical position and momentum. The prepared states
are full rank on the encoded space, not on the entire Fock space.
Likewise, an original-space PVM restriction cannot be imposed on an
unrestricted optical apparatus: unused levels may implement a projective
dilation of an effective POVM. No optical PVM disadvantage or
experimental resource advantage is inferred from this identification.

The two checkers in \texttt{anc/oscillator-family/} verify the
multivariate identities by separate symbolic-polynomial implementations.
The first uses SymPy; the second uses standard-library rational sparse
polynomials and imports none of the first. Their algebraic checks
complement, rather than replace, the kernel and quantitative
matrix-measure arguments above.

\subsection{Exact optimal readout on the oscillator slice}
\label{app:oscillatoroptimal}

The oscillator endpoint admits a stronger result than a gap estimate.
For \(u=0\), we determine the exact minimum risk and an attaining
eight-effect POVM for every \(1\le k\le2\) and \(0<\eta\le1/6\).
The lower bound covers all measurements; only the attaining construction
uses four equally spaced phases at each of two radii.

Retain the moments in Eq.~\eqref{eq:familymoments}, now with
\(\ell_1=1/\sqrt3\), \(\ell_2=\sqrt{2/3}\), and put
\[
 w_0=p/\sqrt3,\qquad m_0=p\sqrt{2/3},\qquad n_0=q+t.
\]
For real \(\xi,\zeta\), define
\begin{align*}
 d&=p^2\zeta(n_0+\zeta)-qt\xi(w_0+\xi),\\
 A&=\frac{\xi m_0pt(n_0+\zeta)}{d},\qquad
 D=\frac{\xi m_0qt(w_0+\xi)}{d},\\
 R_k(\xi,\zeta)&=\begin{pmatrix}
 0&\xi&0&A\\
 -w_0-\xi&0&D&0\\
 0&-m_0-D&0&\zeta\\
 -A&0&-n_0-\zeta&0
 \end{pmatrix},\qquad
 c_i=(R_kS^{-1}R_k^T)_{ii}.
\end{align*}
These are the weighted-Gram formulas of
Appendix~\ref{app:nonscalaroptimal} with different, explicitly stated
ladder entries. Their algebra does not require that appendix's fixed
value of \(k\). Indeed, \(R_k+R_k^T=-(B+B^\dagger)\), and
the only possible off-diagonal weighted row products are
\[
 -\frac{\xi(m_0+D)}p+\frac{A\zeta}t=0,\qquad
 \frac{A(w_0+\xi)}p-\frac{D(n_0+\zeta)}q=0.
\]
Consequently, with \(A_0=T_0-\operatorname{diag}(c_i)\),
\begin{equation}
 F(r\omega)-A_0=
 D(\omega)(rS+R_k)S^{-1}(rS+R_k)^TD(\omega)^\dagger\succeq0
 \label{eq:oscillatorglobalfactor}
\end{equation}
for every \(r\ge0\), \(|\omega|=1\), including the origin.
Here \(D(\omega)=\operatorname{diag}(1,\omega,\omega^2,\omega^3)\),
distinct from the scalar entry \(D\) in \(R_k\).

We specify the exact branch through normalization, not stationarity.
Reorder \(R_kS^{-1}\) as \(1,3,2,4\), obtaining off-diagonal blocks
\(K,L\), and set
\[
 \sigma=\Tr(KL),\qquad \kappa=\det(KL),\qquad
 h(x)=x^2-\sigma x+\kappa.
\]
Apply the tridiagonal null-vector recurrence in
Appendix~\ref{app:nonscalaroptimal} with these \(w_0,m_0,n_0,p,q,t,c_i\).
At the roots of \(h\), write the squared components as
\(\nu_i(x)^2=E_i+X_i x\), with \(\nu_1=1\).
The explicit rational formulas there give
\(y=(1-E_2)/X_2\) and the two equations
\begin{equation}
 G_3(k;\xi,\zeta)=E_3+X_3y-1=0,\qquad
 G_4(k;\xi,\zeta)=E_4+X_4y-1=0.
 \label{eq:oscillatornormalization}
\end{equation}
All their denominators are nonzero on the boxes used below. On each box,
\[
 \sigma>0,\quad\kappa>0,\quad\sigma^2>4\kappa,
 \quad X_2\ne0,\quad h(y)<0.
\]
Thus the roots \(x_-<x_+\) are positive and distinct, and
\(\alpha_+=(y-x_-)/(x_+-x_-)\), \(\alpha_-=1-\alpha_+\)
are positive. With \(r_s=\sqrt{x_s}\) and the real vectors
\(\nu_s=\nu(x_s)\), the effects and physical reports are
\begin{equation}
 M_{s,\omega}=\frac{\alpha_s}{4}
 D(\omega)\nu_s\nu_s^TD(\omega)^\dagger,
 \qquad z_{s,\omega}=\frac\eta2 r_s\omega,
 \quad \omega\in\{1,i,-1,-i\}.
 \label{eq:oscillatorattaining}
\end{equation}
Equation~\eqref{eq:oscillatornormalization} gives every diagonal entry
of \(\sum M\) equal to one; summing the four phases removes all
off-diagonal entries. The vectors are left-null vectors:
\((r_sS+R_k)^T\nu_s=0\). They therefore annihilate the residual
in Eq.~\eqref{eq:oscillatorglobalfactor}.

Integrating that positive factor against any normalized POVM gives the
global lower bound \(1-g^2\sum_i c_i\), where \(g=\eta/2\).
The displayed measurement attains it exactly. Hence
\begin{equation}
 \boxed{\displaystyle
 \mathcal L_{\min}(0,k,\eta)
 =1-\frac{\eta^2}{4}\sum_{i=1}^4 c_i(k).}
 \label{eq:oscillatorexactrisk}
\end{equation}
This is a matching lower bound and measurement, not a numerical
agreement or an optimum within a two-orbit ansatz. The arbitrary-outcome
integration from the preceding subsections applies unchanged.

\paragraph{Exact branch selection on the full interval.}
The ancillary directory \texttt{anc/oscillator-optimal/} supplies
20\,000 closed parameter intervals
\[
 I_j=[1+j/20000,1+(j+1)/20000],\qquad 0\le j<20000.
\]
Their union is exactly \([1,2]\). For each \(I_j\), a listed rational
center \(b_j\in\Q^2\) and radius \(\varepsilon=7/10^6\) define
\(\mathcal B_j=b_j+[-\varepsilon,\varepsilon]^2\).
For every \(k\in I_j\), select the unique root of
Eq.~\eqref{eq:oscillatornormalization} in \(\mathcal B_j\).
The two certificate files contain the intervals and centers; no
floating-point approximation is used as the definition of the root.

Here is the existence and uniqueness argument verified on every closed
box. An invertible rational preconditioner \(C_j\) obeys
\(\|I-C_j\partial_{(\xi,\zeta)}G(\mathcal B_j,I_j)\|_\infty<1\).
The centered image
\[
 b_j-C_jG(b_j,k)+
 [I-C_j\partial_{(\xi,\zeta)}G(\mathcal B_j,I_j)]
       (\mathcal B_j-b_j)
\]
lies strictly inside \(\mathcal B_j\), uniformly for \(k\in I_j\).
To bound its parameter dependence, the implementations use the mean-value
identity centered at the midpoint \(k_j\) of \(I_j\):
\[
 G(b_j,k)=G(b_j,k_j)+
       \partial_kG(b_j,I_j)(k-k_j),
\]
where the last expression denotes an interval enclosure.
The contraction theorem then proves a root for every real parameter
in the interval, not merely at its midpoint. It also proves uniqueness
within the stated root box and nonsingularity of the normalization
Jacobian. Pole exclusion and all the strict radius/mixture inequalities
are checked on the entire same box.
At a shared endpoint either adjoining box may be used: both constructions
attain a universal lower bound, so their minimum-risk values agree.
No uniqueness of the optimal measurement is asserted.

\texttt{verify\_oscillator.py} uses outward dyadic rational intervals
and forward derivatives. \texttt{independent\_oscillator.py} imports none
of it, instead using decimal-rational intervals, a separately assembled
weighted matrix and block determinants. The reduced null-vector square
coefficients are independently derived by quadratic quotient recurrence
in \texttt{matching\_identities.py}. Exact interval arithmetic verifies
the same full coverage and strict predicates in both implementations.
For algebraic \(k\), the isolated roots, measurement entries and risk
are algebraic; Eq.~\eqref{eq:oscillatorexactrisk} also defines the exact
optimum for arbitrary real \(k\in[1,2]\).
The result does not determine the minimum number of outcomes or the
projective optimum on this slice, nor the exact risks for all \(u\).

\end{document}